\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Identifying a Deviator in a Coalition},pdfauthor={Tohid Atashbar}]{hyperref}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\DeclareTextCommandDefault{\textsection}{\ensuremath{\mathsection}}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Ee}{\mathbb E}
\newcommand{\ind}{\mathbf{1}}

\title{Identifying a Deviator in a Coalition\\[0.6ex] \large Sharp False-Blame Bounds and an Application to Stochastic Games\thanks{This paper is part of a continuing series of studies in game theory and economic theory by the author. Other papers in the series include \emph{Approximate Nash Equilibrium Without Observable Mixing} (\href{https://doi.org/10.5281/zenodo.25175665}{doi:10.5281/zenodo.25175665}); \emph{The Typical Random Game Has Fewer Nash Equilibria Than the Average} (\href{https://doi.org/10.5281/zenodo.25111642}{doi:10.5281/zenodo.25111642}); \emph{Continuation Resets in Recursive Stochastic Games} (\href{https://doi.org/10.5281/zenodo.25139020}{doi:10.5281/zenodo.25139020}); \emph{Quantitative Verification of Independently Randomised Teams} (\href{https://doi.org/10.5281/zenodo.25139723}{doi:10.5281/zenodo.25139723}); \emph{Finite Private Implementation Is Undecidable} (\href{https://doi.org/10.5281/zenodo.25110340}{doi:10.5281/zenodo.25110340}); \emph{Private Information and the Limits of Coordination} (\href{https://doi.org/10.5281/zenodo.25109693}{doi:10.5281/zenodo.25109693}); \emph{How Many Private Messages Does Coordination Require?} (\href{https://doi.org/10.5281/zenodo.25105024}{doi:10.5281/zenodo.25105024}); \emph{A Finite Certificate for Exact-Equilibrium Nonexistence in Cyclic Quitting Games} (\href{https://doi.org/10.5281/zenodo.25037246}{doi:10.5281/zenodo.25037246}), the first of a group of papers on quitting games; \emph{A Doubling Construction that Makes the Lemke--Howson Algorithm Exponential from Every Starting Label on Zero-Sum Games} (\href{https://doi.org/10.5281/zenodo.24636373}{doi:10.5281/zenodo.24636373}); \emph{Pittel's Second-Moment Conjecture for Nearly Balanced Stable Matching Markets Is False} (\href{https://doi.org/10.5281/zenodo.24634627}{doi:10.5281/zenodo.24634627}); \emph{Curvature Bounds for Unique Equilibrium with Separable Utilities} (\href{https://doi.org/10.5281/zenodo.25142996}{doi:10.5281/zenodo.25142996}); \emph{Uniqueness of Equilibrium with Many Goods and One Highly Curved Good} (\href{https://doi.org/10.5281/zenodo.25167256}{doi:10.5281/zenodo.25167256}); and \emph{Linearizing Heterogeneous-Agent Models in Aggregate Shocks} (\href{https://doi.org/10.5281/zenodo.25167769}{doi:10.5281/zenodo.25167769}). The series continues. The current list, with a summary of each paper and links to its programs and archived versions, is at \url{https://github.com/tatashbar/tatashbar/blob/main/REPOSITORIES.md}; for the latest additions see its sections ``Computing equilibria'', ``Information design and coordination'', ``Quitting games'', ``Matching markets'', ``Stochastic games and verification'', ``General equilibrium'', ``Voting and committee elections'' and ``Heterogeneous agents''.}}
\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily
represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version v1.1, 14 December 2026}

\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
\noindent Can a public record of play identify a deviator when several players coordinate their deviations? Fix a prescribed profile of independent behavioral strategies and a bad event of probability \(p\) under it. When the event occurs, one likelihood rule names a player; it uses neither the deviating coalition nor its size. Against every coalition of size \(k\) and every strategy of that coalition, the probability of naming a given honest player is at most \(p^{1/(k+1)}\); a randomized label gives \(p^{1/(k+1)}/(k+1)\). The exponent and the deterministic constant are sharp for every \(k\), and the randomized constant is sharp when all but one player may deviate. For that case this answers a question in the first version of the work of Alon, Gunby, He, Shmaya and Solan on identifying a single deviator. The rule is computed by backward recursion, allows public stochastic transitions, and extends to Borel events. In finite stochastic games in which realized actions are observed but mixing probabilities are not, the rule transfers payoffs of discounted approximate Nash equilibria that absorb well before the discount horizon to uniform equilibrium payoffs; this is the discounted counterpart of a recent finite-horizon result proved by the same construction. In recursive games the opposite endpoint and mixtures without a critical timescale transfer as well. The same tools give another proof of a recent result: in finite recursive games the limits of terminal-payoff approximate equilibrium payoffs are exactly the uniform equilibrium payoffs. Finally, for every intermediate discounted absorption level there is a three-player quitting game with positive rewards in which every sequence of stationary discounted equilibria has that level and converges to a payoff that no sequence of long-run approximate equilibria approaches.
\end{abstract}



\section{Introduction}

A realized action can be consistent with a prescribed lottery even when the player who took it has abandoned the lottery. This makes it difficult to assign responsibility for an unexpected outcome. A test against one specified alternative distribution is not enough: a deviator may adapt to every observed move, and several deviators may coordinate their plans.

We study the following question. A prescribed profile of independent behavioral strategies gives probability \(p\) to a specified bad event. When the event occurs, an observer must name one player. How small can the probability of naming a given honest player be, uniformly over the strategies of the other players? Alon, Gunby, He, Shmaya and Solan \cite{alonjournal} show, by a minimax argument, that for a single deviator a blame function exists whose probability of blaming someone other than the deviator is of order \(\sqrt p\). The first version of their work \cite[Sec.~5]{alonpre} asks whether a blame function can still protect each player when all other players may deviate; this is the case \(k=n-1\) below. The published article does not keep that question. It notes instead that identifying all deviators can be impossible \cite[Remark~2.5]{alonjournal}, asks whether an efficient procedure constructs a blame function for every given problem \cite[Remark~2.11]{alonjournal}, and asks for explicit blame functions for random walks run for \(N\) steps, with better performance than its own explicit rule in one dimension and with the rate of its existence theorem in two dimensions \cite[Sec.~5]{alonjournal}.

We split the likelihood ratio of the law conditioned on the bad event into one account per player. The order used to compute the accounts is not an order of play: actions are chosen simultaneously, and after they are observed the analyst processes them in a fixed order. The factor of an honest player has conditional mean one even after the earlier actions in that order are revealed, and the accounts multiply to the full likelihood ratio on the event. If an honest player has the largest account, a product of accounts that belong to honest players only must be large. This gives the exponent \(1/(k+1)\), where \(k\) is the number of deviators, although the rule does not know \(k\) (Theorem~\ref{thm:coalition}). The exponent and the deterministic constant cannot be improved, nor can the randomized constant when \(k=n-1\) (Proposition~\ref{prop:lower}); for \(k=n-1\) this answers the question of \cite[Sec.~5]{alonpre} with the function \(g(x)=(1-x)^{1/n}\). We also bound the probability of naming any honest player (Proposition~\ref{prop:aggregate}), make explicit the halving of the suspect set remarked in \cite[Sec.~5]{alonjournal} (Proposition~\ref{prop:halving}), and obtain explicit rules with the rates \(O(N^{-1/4})\) and \(O((\log N)^{-1/2})\) for walks run for \(N\) steps in one and two dimensions, with a model of the walk that we fix (Corollary~\ref{cor:walks}). The rule is computed by backward recursion in time polynomial in the size of an explicit finite tree.

The application concerns the relation between discounted and long-run equilibria of finite stochastic games in which realized actions are observed and mixing probabilities are not. Suppose a discounted approximate Nash profile reaches an absorbing state well before its discount horizon, with high probability under prescribed play. A deviator might extend play. Rather than assuming that this cannot happen, we use the now rare survival event to name a player and then punish the named player. This gives a uniform equilibrium payoff without stationarity of the discounted profiles and without fast absorption under deviations (Theorem~\ref{thm:endpoints}(a)). The finite-horizon counterpart of this statement, for approximate equilibria of the game with \(N\) stages that absorb fast, is proved by the same construction in the public repository \cite[\nolinkurl{archive/fast-exit.md}]{cowgill}: a prefix, blame on the timeout event with the rule of Alon et al., and a minmax punishment. Our statement is the discounted counterpart of that theorem; as there, the approximate equilibria may depend on the whole history, and the blame step uses the explicit rule of Theorem~\ref{thm:coalition}. In recursive games a second result handles the opposite endpoint, when prescribed absorption is much slower than the discount horizon (Theorem~\ref{thm:endpoints}(b)), and mixtures of the two endpoints transfer as well (Proposition~\ref{prop:mixture}). The same tools give another proof of a recent result of \cite[\nolinkurl{archive/recursive-uniformization.md}]{cowgill}: in finite recursive games the limits of terminal-payoff approximate equilibrium payoffs are exactly the uniform equilibrium payoffs (Corollary~\ref{cor:terminal}). The intermediate regime cannot be covered by a theorem based only on discounted absorption mass: for every level \(c\in(0,1)\) we give a three-player quitting game in which every sequence of stationary discounted equilibria has absorption level \(c\) and the wrong long-run payoff (Proposition~\ref{prop:counter}).

\paragraph{Related work.}
The single-deviator results of Alon et al.\ \cite{alonjournal} and their use in stochastic games with general payoffs by Flesch and Solan \cite{fleschsolan} are the closest antecedents to our construction. We do not claim that rare-event attribution, or its use in punishments, is new. For one deviator Alon et al.\ blame the player with the largest likelihood ratio of a given deviation and use the Cauchy--Schwarz inequality \cite[Lemma~4.1]{alonjournal}; our accounts replace the unknown deviation by the law conditioned on the bad event, and the Cauchy--Schwarz inequality by H\"older's inequality. Their tightness example for two players \cite[Sec.~3.1]{alonjournal}, their remark on halving the suspect set \cite[Sec.~5]{alonjournal} and their Borel--Cantelli argument for events of probability one \cite[Theorem~2.9]{alonjournal} are used below and credited where they occur. Flesch and Solan \cite[Remark~4.11]{fleschsolan} already treat a stochastic transition as the move of a nature player in the single-deviator setting; the public outcome of our model is such a move. Simon \cite[Sec.~5]{simon} discusses why the identification of a deviator can be statistical, and hence difficult, with three or more players. Sequential tests by supermartingales go back to Ville \cite{ville}. Recent work applies them to compliance in repeated games \cite{capitaine} and to testing equilibrium play \cite{gauthier}; there the alternative is a prespecified or estimated policy, or the tests bet on payoffs, while here the tilted law comes from an arbitrary event. Dani, Hayes, Pettie and Saia \cite{dani} study a different coalition problem, the accusation of a corrupt vertex of a graph from the cover time of a token. For one deviator and a finite tree of draws, the deterministic rule of Theorem~\ref{thm:coalition} and the bound \(\sqrt{(n-1)p}\) of Proposition~\ref{prop:aggregate} are essentially the rule and the bound of Lemma~3.5 of Schiffner \cite{schiffnerpaper}, where they are used in a proof of the existence of uniform equilibrium payoffs; there the ratios of Nature's draws enter none of the products the rule compares, and if the first unsupported draw on the bad event is Nature's, any player may be named.

For stochastic games, our punishments are the uniform minmax punishments of Mertens and Neyman \cite{mertensneyman} and Neyman \cite{neyman2003}, in the abstract form of Lemma~4.5 of Neyman's recent preprint \cite{neyman}. Neyman \cite{neyman} proves existence of lim-average approximate equilibria when mixed actions are observed; we use his estimate, not his construction. For stationary discounted equilibria of absorbing games, the limit of the discounted absorption weight is a classical starting point for the construction of uniform equilibria \cite{vt,solan1999}; Solan's book \cite{solanbook} gives an introduction to the vanishing-discount approach. The public repository \cite{cowgill} contains, besides the finite-horizon fast-absorption theorem mentioned above, the equality of terminal and uniform equilibrium payoffs in finite recursive games with signed rewards and several live states, together with the example given after Corollary~\ref{cor:terminal}; its proofs use the single-deviator rule of Alon et al. The positive case with one live state is in Solan and Vieille \cite[Remark~2.9]{solanvieille}, and for recursive absorbing games with a single nonabsorbing entry Solan \cite[Theorem~11.8]{solanbook} shows that an undiscounted \(\epsilon\)-equilibrium is a uniform \(2\epsilon\)-equilibrium and conversely, for the same profile. For finite quitting games, the Lean repository \cite{elazarg} contains a formal proof that existence of terminal approximate equilibria at every positive error is equivalent to existence of a uniform equilibrium payoff. Sorin \cite{sorin} gives a two-player absorbing game in which the payoffs of the discounted equilibria converge to a vector that is not a uniform equilibrium payoff. Flesch, Thuijsman and Vrieze \cite{ftv} give a three-player recursive quitting game with no stationary \(\epsilon\)-equilibrium for the limiting average reward, whose equilibria are cyclic Markov profiles; see also \cite[Sec.~12.2]{solanbook}. The solo-quit rows of our game in Section~\ref{sec:counter} follow the cyclic pattern of their game. The point of Proposition~\ref{prop:counter} is that every prescribed level in \((0,1)\) is attained, on every sequence of stationary discounted equilibria, with positive rewards.

\section{Public transcripts and coalition attribution}\label{sec:attribution}

\paragraph{The model.}
There are \(n\ge2\) players. Play proceeds in stages \(t=1,2,\ldots\). A public history \(h\) is the record of the stages played so far; \(h_t\) denotes the history after \(t\) stages and \(h_0\) the empty history. At a history \(h\) each player \(i\) has a finite nonempty action set \(A_i(h)\). Under the \emph{reference law} \(P\), the players draw their actions \(a_i\) independently, with laws \(x_i(\cdot\mid h)\); then a public outcome \(z\) (for example a new state) is drawn from a finite set with law \(q(\cdot\mid h,a)\), where \(a=(a_1,\ldots,a_n)\). All actions and the outcome are observed, and the next history is \((h,a,z)\). The mixing probabilities are not observed. A finite horizon is the special case in which all sets are singletons after some stage. The set \(\Omega\) of infinite paths, with the topology generated by the cylinders \([h]\) of paths extending a finite history \(h\), is compact and metrizable; events are Borel subsets of \(\Omega\). For a history \(h\), let \(P_h\) be the reference law of the continuation from \(h\).

A coalition \(C\subseteq\{1,\ldots,n\}\) of size \(k\) deviates. The players outside \(C\) are \emph{honest}; write \(I\) for their set. A \emph{coalition law} \(P'\) is the law of play when, at each stage, the coalition's actions are a function of the current public history and of a random element \(U\) (shared randomness of the coalition, independent of everything else), each honest player \(j\) draws \(a_j\) from \(x_j(\cdot\mid h)\) independently of \(U\), of the past and of the other honest draws, and the outcome is drawn from \(q(\cdot\mid h,a)\) independently of everything else given \((h,a)\). This includes every adaptive and correlated strategy of the coalition. Let \(\mathcal G_t\) be the \(\sigma\)-field generated by \(U\) and \(h_t\); the coalition's actions at stage \(t+1\) are \(\mathcal G_t\)-measurable. For \(C=\emptyset\), \(P'=P\).

A \emph{rule} names a player on a bad event \(E\). A \emph{false blame of \(i\)} means naming \(i\) on \(E\) when \(i\notin C\). We bound its unconditional probability under \(P'\), not the probability conditional on \(E\). We write \(p=P(E)\). An event \(E\) is \emph{certified at a public stopping time} \(\tau\) if \(\{\tau<\infty\}=E\). This holds exactly when \(E\) is open: for an open \(E\), let \(\tau\) be the first \(t\) with \([h_t]\subseteq E\). Events that depend on a fixed number of stages are of this kind.

\paragraph{Accounts.}
Fix \(E\). For a history \(h\) put \(\pi(h)=P_h(\{\omega:(h,\omega)\in E\})\), the reference probability of \(E\) given \(h\). For an action profile \(a\) at \(h\) and \(0\le i\le n\) put
\[
 \pi(h,a_{\le i})=\sum_{a_{i+1},\ldots,a_n}\ \prod_{j>i}x_j(a_j\mid h)\sum_z q(z\mid h,a)\,\pi(h,a,z),
\]
so that \(\pi(h,a_{\le0})=\pi(h)\), and write \(\pi(h,a)=\pi(h,a_{\le n})\) and \(a_{<i}=a_{\le i-1}\). These numbers satisfy
\begin{equation}\label{eq:recursion}
 \pi(h,a_{<i})=\sum_{b\in A_i(h)}x_i(b\mid h)\,\pi(h,a_{<i},b),\qquad
 \pi(h,a)=\sum_z q(z\mid h,a)\,\pi(h,a,z).
\end{equation}
A stage played at \(h\) with actions \(a\) and outcome \(z\) is \emph{supported} if \(x_j(a_j\mid h)>0\) for every \(j\) and \(q(z\mid h,a)>0\). At a supported stage define the factors
\[
 D_i=\frac{\pi(h,a_{\le i})}{\pi(h,a_{<i})}\quad(1\le i\le n),\qquad D_0=\frac{\pi(h,a,z)}{\pi(h,a)},
\]
with the convention \(0/0=1\). By \eqref{eq:recursion}, at a supported stage a zero denominator forces a zero numerator, so every factor is either a ratio with positive denominator or \(0/0=1\). The \emph{accounts} start at \(X_i(0)=1\). If stages \(1,\ldots,t+1\) are all supported, \(X_i(t+1)=X_i(t)D_iD_0^{1/n}\), with the factors of stage \(t+1\); otherwise \(X_i(t+1)=X_i(t)\). Thus all accounts freeze from the first unsupported stage on, that stage included. For a set \(J\) of players write \(X_J=\prod_{j\in J}X_j\).

\paragraph{Two facts.}
(F1) \emph{Product identity.} If \(p>0\) and stages \(1,\ldots,t\) are supported, then \(\prod_{i=1}^nX_i(t)=\pi(h_t)/p\).

Indeed, consider one supported stage at \(h\). If \(\pi(h)=0\), every partial sum is zero by \eqref{eq:recursion}, all factors equal \(0/0=1\), and \(\pi(h,a,z)=0\). If \(\pi(h)>0\) and all partial sums are positive, the factors telescope to \(\pi(h,a,z)/\pi(h)\). If \(\pi(h)>0\) and \(i^*\) is the first index with \(\pi(h,a_{\le i^*})=0\) (with \(i^*=n+1\) meaning \(\pi(h,a,z)=0\)), the factors up to \(i^*\) multiply to zero, the later partial sums vanish by \eqref{eq:recursion}, the later factors equal one, and \(\pi(h,a,z)=0\). In every case \(\prod_iD_i\cdot D_0=\pi(h,a,z)/\pi(h)\), with \(0/0=1\). Each account receives \(D_0^{1/n}\), so the product of the accounts receives \(D_0\). Induction from \(\pi(h_0)=p\) gives (F1). If \(E\) is certified at \(\tau\), then on \(\{\tau<\infty\}\) the cylinder \([h_\tau]\) lies in \(E\), because \(\tau\) is a stopping time, so \(\pi(h_\tau)=1\) and
\begin{equation}\label{eq:product}
 \prod_{i=1}^nX_i(\tau)=\frac1p\qquad\text{on \(E\) when stages \(1,\ldots,\tau\) are supported.}
\end{equation}

(F2) \emph{Supermartingale.} Under every coalition law \(P'\) and for every set \(J\subseteq I\) of honest players, \((X_J(t))_{t\ge0}\) is a nonnegative supermartingale with respect to \((\mathcal G_t)\). Consequently, if \(E\) is certified at \(\tau\),
\begin{equation}\label{eq:supermart}
 \Ee'\bigl[X_J(\tau)\ind_{\{\tau<\infty\}}\bigr]\le1 .
\end{equation}

Proof of (F2). Under \(P'\), honest actions and outcomes lie in their supports almost surely, so a stage is unsupported only if a coalition action lies outside its support; whether this happens at stage \(t+1\) is \(\mathcal G_t\)-measurable. On the \(\mathcal G_t\)-measurable event that an earlier stage was unsupported or that the coalition's action at stage \(t+1\) is unsupported, \(X_J(t+1)=X_J(t)\). On the complement, \(X_J(t+1)=X_J(t)\prod_{j\in J}D_jD_0^{|J|/n}\) almost surely. Conditional on \(\mathcal G_t\) and on the whole action profile \(a\), the outcome has law \(q(\cdot\mid h_t,a)\), so \(\Ee'[D_0\mid\mathcal G_t,a]=1\) (directly if \(\pi(h_t,a)>0\), and because \(D_0=1\) otherwise). Since \(|J|\le n\), Jensen's inequality gives \(\Ee'[D_0^{|J|/n}\mid\mathcal G_t,a]\le1\), hence \(\Ee'[\prod_{j\in J}D_jD_0^{|J|/n}\mid\mathcal G_t]\le\Ee'[\prod_{j\in J}D_j\mid\mathcal G_t]\). Let \(j_1<\cdots<j_m\) be the elements of \(J\). Conditional on \(\mathcal G_t\) and on the coordinates \(a_{<j_m}\), the action \(a_{j_m}\) has law \(x_{j_m}(\cdot\mid h_t)\): the coalition's actions are \(\mathcal G_t\)-measurable and honest draws are independent of each other and of \(U\). Hence, by \eqref{eq:recursion},
\[
 \Ee'[D_{j_m}\mid\mathcal G_t,a_{<j_m}]=\sum_{b:\,x_{j_m}(b\mid h_t)>0}x_{j_m}(b\mid h_t)\frac{\pi(h_t,a_{<j_m},b)}{\pi(h_t,a_{<j_m})}=1,
\]
where, if \(\pi(h_t,a_{<j_m})=0\), every term is \(x_{j_m}(b\mid h_t)\cdot1\). The factors \(D_{j_1},\ldots,D_{j_{m-1}}\) are functions of \(a_{<j_m}\), so the tower property removes \(D_{j_m}\); repeating, \(\Ee'[\prod_{j\in J}D_j\mid\mathcal G_t]=1\). Thus \(\Ee'[X_J(t+1)\mid\mathcal G_t]\le X_J(t)\). For \eqref{eq:supermart}, optional stopping at the bounded times \(\tau\wedge t\) gives \(\Ee'[X_J(\tau\wedge t)]\le1\), and Fatou's lemma as \(t\to\infty\) on \(\{\tau<\infty\}\) gives the claim; \(\tau\) is a stopping time for \((\mathcal G_t)\) because it is one for the public histories. \(\square\)

\paragraph{The rules.}
Let \(E\) be certified at \(\tau\) and \(p>0\). At time \(\tau\) on \(E\):
\begin{itemize}
\item if some stage \(s\le\tau\) is unsupported, take the first such stage and name the least index among the players whose action there lies outside its support (if only the outcome lies outside its support, name player 1);
\item otherwise the \emph{deterministic rule} names the least index \(i\) that maximizes \(X_i(\tau)\) (ties are broken by the fixed order), and the \emph{randomized rule} names \(i\) with probability \(X_i(\tau)/\sum_jX_j(\tau)\), using a lottery of the observer that is independent of play.
\end{itemize}
The first item alone, applied whenever \(p=0\), is the \emph{support rule}. By \eqref{eq:product} all accounts are positive in the second item. The random label is an option for the observer; it does not assume a public randomizing device in the game application of Section~\ref{sec:transfer}, which uses only the deterministic rule. The nature multiplier \(D_0^{1/n}\) is common to all accounts, so it affects neither the maximizer nor the normalized weights; its role is in the proof.

\begin{theorem}[One rule for every coalition]\label{thm:coalition}
Let \(E\) be a Borel event and \(p=P(E)\), with \(0\le p\le1\).
\begin{enumerate}
\item[(a)] Let \(p>0\) and let \(E\) be certified at a public stopping time \(\tau\). For every coalition \(C\) of size \(k\in\{0,\ldots,n-1\}\), every coalition law and every honest \(i\notin C\), the probability that the deterministic rule names \(i\) is at most \(p^{1/(k+1)}\), and the probability that the randomized rule names \(i\) is at most \(\min\{p^{1/(k+1)}/(k+1),\,p^{1/n}/n\}\). The rules do not depend on \(C\) or \(k\).
\item[(b)] Let \(p>0\) and let \(E\) be any Borel event. There are a deterministic rule and a randomized rule on \(E\), Borel functions of the whole path that need not decide at a finite time, with the same bounds as in (a).
\item[(c)] Let \(p=0\). There is a deterministic rule on \(E\), a Borel function of the whole path, that names each honest player with probability zero, for every coalition and every coalition law. If \(E\) is certified at a public stopping time \(\tau\), the support rule decides at \(\tau\) on every path of \(E\) and, under every coalition law, names an honest player with probability zero.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(a).} Fix \(C\), \(P'\) and \(i\in I\). Under \(P'\) the honest actions and the outcomes lie in their supports almost surely, so on \(E\) the first item of the rules names a coalition member almost surely. It remains to bound the probability of naming \(i\) on the event \(E_s\) that \(E\) occurs and stages \(1,\ldots,\tau\) are supported. If \(k=0\), then \(P'=P\) and this probability is at most \(P(E)=p\). Let \(k\ge1\) and put \(Y_i=X_i^{k/(k+1)}X_I^{1/(k+1)}\). By H\"older's inequality with exponents \((k+1)/k\) and \(k+1\), and by \eqref{eq:supermart} for \(J=\{i\}\) and \(J=I\),
\begin{equation}\label{eq:holder}
 \Ee'\bigl[Y_i(\tau)\ind_{\{\tau<\infty\}}\bigr]\le\Ee'\bigl[X_i(\tau)\ind_{\{\tau<\infty\}}\bigr]^{k/(k+1)}\,\Ee'\bigl[X_I(\tau)\ind_{\{\tau<\infty\}}\bigr]^{1/(k+1)}\le1 .
\end{equation}
Deterministic rule: if it names \(i\) on \(E_s\), then \(X_j(\tau)\le X_i(\tau)\) for every \(j\in C\), so by \eqref{eq:product} \(1/p=X_I\prod_{j\in C}X_j\le X_IX_i^k\) at \(\tau\), that is, \(Y_i(\tau)\ge p^{-1/(k+1)}\). By Markov's inequality and \eqref{eq:holder}, this has probability at most \(p^{1/(k+1)}\).

Randomized rule: on \(E_s\), by the inequality between arithmetic and geometric means applied to the \(k+1\) accounts of \(C\cup\{i\}\), and by \eqref{eq:product} in the form \(\prod_{j\in C}X_j=1/(pX_I)\),
\[
 \frac{X_i}{\sum_jX_j}\le\frac{X_i}{X_i+\sum_{j\in C}X_j}\le\frac{X_i}{(k+1)\bigl(X_i\prod_{j\in C}X_j\bigr)^{1/(k+1)}}=\frac{p^{1/(k+1)}}{k+1}\,Y_i
\]
at \(\tau\). The probability of naming \(i\) is the expectation of the left side on \(E_s\), which is at most \(p^{1/(k+1)}/(k+1)\) by \eqref{eq:holder}. For every \(k\), including \(k=0\), applying the same inequality to all \(n\) accounts gives \(\sum_jX_j\ge n(\prod_jX_j)^{1/n}=np^{-1/n}\), so the weight of \(i\) is at most \(p^{1/n}X_i/n\), and \eqref{eq:supermart} with \(J=\{i\}\) gives the bound \(p^{1/n}/n\).

\emph{(c).} Let \(p=0\). If \(E\) is certified at \(\tau\), then on \(E\) the cylinder \([h_\tau]\) lies in \(E\) and so has reference probability zero; this probability is the product of the probabilities \(x_j(a_j\mid h)\) and \(q(z\mid h,a)\) along \(h_\tau\), so some stage \(s\le\tau\) is unsupported, and the support rule decides at \(\tau\). As in (a), under every coalition law it names, almost surely, only coalition members, so each honest player is named with probability zero. For a general Borel \(E\) with \(P(E)=0\) we use the device of the proof of Theorem~2.9 of \cite{alonjournal}. Since \(P\) is a Borel probability on a metric space, it is outer regular, so for each \(m\ge1\) there is an open set \(O_m\supseteq E\) with \(P(O_m)\le2^{-mn}\); \(O_m\) is open, hence certified at the first \(t\) with \([h_t]\subseteq O_m\). If \(P(O_m)>0\), let \(L_m\) be the deterministic rule of (a) for \(O_m\); if \(P(O_m)=0\), let \(L_m\) be the support rule for \(O_m\), which decides on \(O_m\) by the first part of this paragraph. For every coalition law and every honest \(i\), the probability that \(L_m\) names \(i\) on \(E\) is at most \(P(O_m)^{1/(k+1)}\le2^{-mn/(k+1)}\le2^{-m}\), because \(k+1\le n\) (and it is zero in the second case). On \(E\) let \(L\) be the least index that equals \(L_m\) for infinitely many \(m\); it exists because there are finitely many players, and it is a Borel function of the path. By the Borel--Cantelli lemma, each honest \(i\) equals \(L_m\) for infinitely many \(m\) only on a \(P'\)-null set, so \(L\) names \(i\) with probability zero.

\emph{(b).} Let \(p>0\) and \(E\) Borel. Define the accounts at all finite times as above, with \(\pi(h_t)=P_{h_t}(\{\omega:(h_t,\omega)\in E\})\). By (F1), on paths whose stages are all supported, \(\prod_jX_j(t)=\pi(h_t)/p\) for every \(t\). Under \(P\), \(\pi(h_t)=P(E\mid h_t)\) almost surely, and by L\'evy's upward theorem \(\pi(h_t)\to1\) almost surely on \(E\). Let \(N\) be the set of paths of \(E\) whose stages are all supported and on which \(\pi(h_t)\) does not tend to one; it is Borel and \(P(N)=0\). The rules are as follows. On paths of \(E\) with an unsupported stage, name the player chosen by the first item of the rules at the first unsupported stage. On \(N\), use the rule of (c) for the null event \(N\). On the remaining paths of \(E\), \(\pi(h_t)\to1\), hence \(\pi(h_t)>0\) for every \(t\) (a zero value would persist, by \eqref{eq:recursion}), and all accounts are positive. There the deterministic rule names the least index that is a maximal account at infinitely many times; such an index exists because some index is maximal at each time. The randomized rule names \(i\) with probability \(w^*_i\), where \(w^*\) is the following cluster point of the normalized accounts \(w(t)=X(t)/\sum_jX_j(t)\) in the simplex: at level \(m\ge1\), among the closed cells of the dyadic grid of side \(2^{-m}\) contained in the cell chosen at level \(m-1\) (the whole cube at level zero), choose the first, in a fixed order, that contains \(w(t)\) for infinitely many \(t\). Such a cell exists because finitely many cells cover the previous one; the nested cells shrink to a point \(w^*\), which is a cluster point of \(w(t)\). Each event ``the cell contains \(w(t)\) for infinitely many \(t\)'' is Borel, so each choice and \(w^*\) are Borel functions of the path; so is the deterministic label.

Fix \(C\), \(P'\) and \(i\in I\). If \(k=0\), then \(P'=P\) and the rules name somebody only on \(E\), which gives the bounds \(p\); the bound \(p^{1/n}/n\) is proved below for every \(k\ge0\), and the bounds with exponent \(1/(k+1)\) for \(k\ge1\) (for \(k=0\) read \(Y_i=X_I\)). As in (a), paths with an unsupported stage are labelled with a coalition member almost surely, and on \(N\) the honest \(i\) is named with probability zero. By (F2), \(X_i(t)\) and \(X_I(t)\) are nonnegative supermartingales under \(P'\); they converge almost surely to finite limits \(X_i(\infty)\), \(X_I(\infty)\) with \(\Ee'[X_i(\infty)]\le1\) and \(\Ee'[X_I(\infty)]\le1\) by Fatou's lemma, so \(\Ee'[Y_i(\infty)]\le1\) by H\"older's inequality as in \eqref{eq:holder}. If the deterministic rule names \(i\), then at infinitely many times \(t\) we have \(X_j(t)\le X_i(t)\) for \(j\in C\) and hence \(X_I(t)X_i(t)^k\ge\pi(h_t)/p\); letting \(t\to\infty\) along these times gives \(X_I(\infty)X_i(\infty)^k\ge1/p\), that is, \(Y_i(\infty)\ge p^{-1/(k+1)}\), and Markov's inequality gives the bound \(p^{1/(k+1)}\). For the randomized rule, the inequality of (a) at time \(t\), with \(\prod_{j\in C}X_j=\pi(h_t)/(pX_I)\), reads \(w_i(t)\le(p/\pi(h_t))^{1/(k+1)}Y_i(t)/(k+1)\), and \(w_i(t)\le(p/\pi(h_t))^{1/n}X_i(t)/n\). Along times with \(w(t)\to w^*\) these give \(w^*_i\le p^{1/(k+1)}Y_i(\infty)/(k+1)\) and \(w^*_i\le p^{1/n}X_i(\infty)/n\); taking expectations gives the two bounds.
\end{proof}

\paragraph{Lower bounds.}
\begin{proposition}[Sharpness]\label{prop:lower}
Let \(n\ge2\), \(1\le k\le n-1\) and \(0<r<1\). There is a one-stage problem with \(p=r^{k+1}\) in which every deterministic rule names some honest player with probability at least \(r=p^{1/(k+1)}\), and every randomized rule names some honest player with probability at least \(r/n=p^{1/(k+1)}/n\), for a suitable coalition of size \(k\) using pure actions. Hence the exponent \(1/(k+1)\) and the deterministic constant \(1\) in Theorem~\ref{thm:coalition} cannot be improved for any \(k\), and for \(k=n-1\) the randomized constant \(1/(k+1)=1/n\) cannot be improved.
\end{proposition}

\begin{proof}
Players \(1,\ldots,k+1\) choose \(0\) or \(1\), with reference probability \(r\) on \(1\); the other players have one action, and there is no outcome draw. The bad event \(E\) is that players \(1,\ldots,k+1\) all choose \(1\), so \(p=r^{k+1}\), and \(E\) consists of a single transcript. A deterministic rule names some player \(L\) on it. If \(L\le k+1\), let \(C=\{1,\ldots,k+1\}\setminus\{L\}\); otherwise let \(C=\{1,\ldots,k\}\). Let the members of \(C\) choose \(1\). Then \(L\) is honest, the bad transcript has probability \(r\) (the one honest chooser among \(1,\ldots,k+1\) chooses \(1\) with probability \(r\)), and \(L\) is named with probability \(r\). A randomized rule gives some player \(L\) weight at least \(1/n\) on the bad transcript; the same coalition makes \(L\) named with probability at least \(r/n\). The consequences follow by comparison with Theorem~\ref{thm:coalition}.
\end{proof}

For \(k=1\) and two players this is the tightness example of \cite[Sec.~3.1]{alonjournal}. For \(k<n-1\) the gap between \(1/n\) and \(1/(k+1)\) for randomized rules is not closed here.

\emph{The question of the first version of \cite{alonpre}.} In \cite[Sec.~5]{alonpre} the authors ask whether there are a blame function \(f\) and a function \(g\) with \(g(x)\to0\) as \(x\to1\) such that, for every player \(i\) and every profile of independent behavioral strategies of all other players, the probability that the target set \(D\) is missed and \(f\) blames \(i\) is at most \(g(P(D))\). Their model is ours with \(E=D^c\), Borel, and no outcome draw. Theorem~\ref{thm:coalition}(b) and (c) with \(k=n-1\) give a deterministic \(f\) with \(g(x)=(1-x)^{1/n}\), and Proposition~\ref{prop:lower} (whose coalitions use pure, hence independent, actions) shows that the exponent \(1/n\) cannot be improved.

\paragraph{Probability of naming some honest player.}
\begin{proposition}[Aggregate error]\label{prop:aggregate}
Let \(p>0\) and let \(E\) be certified at a public stopping time, or Borel with the rules of Theorem~\ref{thm:coalition}(b). Let \(C\) have size \(k\ge1\) and let \(\ell=n-k\) be the number of honest players. Under every coalition law, the probability that the deterministic rule names some honest player is at most \(\ell^{k/(k+1)}p^{1/(k+1)}\), and for the randomized rule it is at most \(\ell^{k/(k+1)}p^{1/(k+1)}/(k+1)\). For one deviator these are \(\sqrt{(n-1)p}\) and \(\sqrt{(n-1)p}/2\). Without deviation the probability of naming anybody is \(p\).
\end{proposition}

\begin{proof}
Let \(E\) be certified at \(\tau\); support violations are handled as in Theorem~\ref{thm:coalition}. Put \(S_I=\sum_{i\in I}X_i\). If the deterministic rule names an honest player at \(\tau\) on the event \(E_s\) of the proof of Theorem~\ref{thm:coalition} (\(E\) occurs and stages \(1,\ldots,\tau\) are supported), every coalition account is at most that player's account, hence at most \(S_I\), and \eqref{eq:product} gives \(1/p\le X_IS_I^k\). By Markov's inequality applied to \((X_IS_I^k)^{1/(k+1)}\), H\"older's inequality, and \eqref{eq:supermart} (which gives \(\Ee'[S_I(\tau)\ind]\le\ell\) and \(\Ee'[X_I(\tau)\ind]\le1\), with \(\ind=\ind_{\{\tau<\infty\}}\)), the probability is at most \(p^{1/(k+1)}\Ee'[X_I^{1/(k+1)}S_I^{k/(k+1)}\ind]\le p^{1/(k+1)}\ell^{k/(k+1)}\). For the randomized rule, the arithmetic--geometric mean inequality over \(C\) gives \(\sum_{j\in C}X_j\ge k(\prod_{j\in C}X_j)^{1/k}=k\,u\) with \(u=(pX_I)^{-1/k}\), and over the \(k+1\) numbers \(S_I,u,\ldots,u\) it gives \(S_I+ku\ge(k+1)(S_Iu^k)^{1/(k+1)}=(k+1)(S_I/(pX_I))^{1/(k+1)}\). Hence the total honest weight satisfies
\[
 \frac{S_I}{\sum_jX_j}\le\frac{p^{1/(k+1)}}{k+1}\,S_I^{k/(k+1)}X_I^{1/(k+1)},
\]
and the same H\"older step gives the bound. For Borel \(E\), the honest sum \(S_I(t)\) and \(X_I(t)\) converge almost surely under \(P'\) with expected limits at most \(\ell\) and \(1\), and the inequalities pass to the limit along the defining times exactly as in the proof of Theorem~\ref{thm:coalition}(b), with \(\pi(h_t)/p\) in place of \(1/p\). Without deviation the rules name somebody exactly on \(E\).
\end{proof}

For one deviator, Theorem~2.6 and Remark~2.8 of \cite{alonjournal} give, under the hypothesis \(P(D)>1-\epsilon\), the bounds \(2\sqrt{(|I|-1)\epsilon}\) for deterministic and \(\sqrt{(|I|-1)\epsilon}\) for random blame functions, in the same unconditional sense; these are twice the quantities of Proposition~\ref{prop:aggregate}. Section~5 of \cite{alonjournal} notes that iterative halving of the set of suspects improves the factor \(\sqrt{|I|-1}\) to \(\lceil\log_2|I|\rceil\). The accounts make this halving explicit.

\paragraph{Halving the suspect set.}
For a set \(G\) of players and a history \(h\) put \(\pi(h,a_G)=\sum_{a_{-G}}\prod_{j\notin G}x_j(a_j\mid h)\,\pi(h,a)\). The \emph{group account} \(F_G\) and the \emph{residual account} \(R_G\) start at one, are multiplied at each stage by \(\pi(h,a_G)/\pi(h)\) and \(\pi(h,a,z)/\pi(h,a_G)\) respectively (with \(0/0=1\)) while all stages so far are supported, and freeze from the first unsupported stage on. As in (F1), \(F_G(t)R_G(t)=\pi(h_t)/p\) on supported paths, so \(F_G(\tau)R_G(\tau)=1/p\) on supported paths of a certified \(E\). The \emph{halving rule} at \(\tau\) on \(E\) names the first violator as before if a stage is unsupported. Otherwise it starts with \(S=\{1,\ldots,n\}\) and, while \(|S|\ge2\), lets \(G\) be the \(\lceil|S|/2\rceil\) smallest elements of \(S\) and replaces \(S\) by \(G\) if \(F_G(\tau)\ge p^{-1/2}\), and by \(S\setminus G\) otherwise; it names the element of the final singleton.

\begin{proposition}[Halving]\label{prop:halving}
Let \(p>0\) and let \(E\) be certified at a public stopping time. For a single deviator \(c\) and every coalition law of \(\{c\}\), the probability that the halving rule names a player other than \(c\) is at most \(\lceil\log_2n\rceil\sqrt p\). For two players this is \(\sqrt p\), which is attained by Proposition~\ref{prop:lower}.
\end{proposition}

\begin{proof}
Unsupported stages are handled as in Theorem~\ref{thm:coalition}: the first violator is \(c\) almost surely. Fix a set \(G\). If \(c\notin G\), \(F_G\) is a nonnegative supermartingale under \(P'\): on the \(\mathcal G_t\)-measurable event that \(c\)'s action is supported, the actions in \(G\) are honest, with product law \(\prod_{j\in G}x_j(\cdot\mid h_t)\) given \(\mathcal G_t\), so the expected multiplier is \(\sum_{a_G}\prod_{j\in G}x_j(a_j\mid h_t)\pi(h_t,a_G)/\pi(h_t)=1\) (or every multiplier is \(0/0=1\)). If \(c\in G\), \(R_G\) is a nonnegative supermartingale: given \(\mathcal G_t\) and \(a_G\), the actions outside \(G\) are honest with product law and the outcome has law \(q\), so the expected multiplier is \(\sum_{a_{-G}}\prod_{j\notin G}x_j(a_j\mid h_t)\sum_zq(z\mid h_t,a)\pi(h_t,a,z)/\pi(h_t,a_G)=1\) (or one by the convention). In both cases optional stopping and Fatou's lemma give \(\Ee'[F_G(\tau)\ind]\le1\), respectively \(\Ee'[R_G(\tau)\ind]\le1\). The test at \(G\) errs for \(c\) if \(c\notin G\) and \(F_G(\tau)\ge p^{-1/2}\), with probability at most \(\sqrt p\) by Markov's inequality, or if \(c\in G\) and \(F_G(\tau)<p^{-1/2}\), which forces \(R_G(\tau)=1/(pF_G(\tau))>p^{-1/2}\), again with probability at most \(\sqrt p\). Let \(S^c_0=\{1,\ldots,n\}\supset S^c_1\supset\cdots\) be the sets that contain \(c\) along the halving; they do not depend on the path. If the rule names a player other than \(c\), the first test that leaves this chain errs. The chain has at most \(\lceil\log_2n\rceil\) tests, because \(|S^c_{l+1}|\le\lceil|S^c_l|/2\rceil\) and so \(|S^c_l|\le\lceil n/2^l\rceil\). A union bound gives the claim.
\end{proof}

\paragraph{Computing the rule.}
For a finite tree, compute \(\pi(h)\) by backward recursion, and the partial sums \(\pi(h,a_{\le i})\) at each history by summing out the remaining coordinates one at a time, as in \eqref{eq:recursion}. The work is at most proportional to \(n\) times the number of pairs of a history and an action profile, plus the number of outcome draws, so it is polynomial in the size of the explicit tree. If the event and the reference law depend on the history only through a finite state, \(\pi\) is a function of that state and the time. An implementation needs only the relative player accounts \(\prod D_i\) for either label, since the common nature multiplier cancels. By contrast, the minimax proof of \cite{alonjournal} gives, for finite horizons, a linear program of doubly exponential size \cite[Remark~2.11]{alonjournal}.

\paragraph{Random walks.}
In \cite[Sec.~3.3]{alonjournal} two players drive, by alternating fair steps, a one-dimensional random walk that starts at \(1\), and the target is a visit to the origin. Section~5 there notes that their existence theorem gives error \(O(N^{-1/4})\) for this walk run for \(N\) steps and \(O((\log N)^{-1/2})\) for a two-dimensional walk that must return to the origin within \(N\) steps, posed without a specified model of how the players drive it; it asks for explicit blame functions with better performance than its own explicit rule in one dimension, and attaining the rate in two dimensions. We fix the following model. The walk starts at the origin of \(\mathbb Z^d\), \(d\in\{1,2\}\). Player 1 moves at odd stages and player 2 at even stages (the other player then has a single action). In the reference law each move is a uniformly chosen unit vector (\(\pm1\) for \(d=1\); one of four for \(d=2\)), so the walk is the simple random walk. The bad event \(E_N\) is that the walk does not return to the origin during the first \(N\) moves. For \(d=1\) the walk of \cite[Sec.~3.3]{alonjournal}, started at \(1\) with target a visit to the origin within \(N-1\) moves, is covered as well: by symmetry its probability of avoiding the origin equals \(P(E_N)\), and the proof below applies unchanged.

\begin{corollary}[Explicit rules for random walks]\label{cor:walks}
In this model the deterministic rule of Theorem~\ref{thm:coalition} for \(E_N\) is computed by backward recursion over pairs of a stage and a position in \(O(N^{d+1})\) arithmetic operations, and under every strategy of either player it names the other, honest, player with probability at most \(\sqrt{P(E_N)}\), which is \(O(N^{-1/4})\) for \(d=1\) and \(O((\log N)^{-1/2})\) for \(d=2\).
\end{corollary}

\begin{proof}
Theorem~\ref{thm:coalition}(a) with \(n=2\) and \(k=1\) gives the bound \(\sqrt{P(E_N)}\); the event depends on the first \(N\) stages. For the simple random walk the probability of no return to the origin during \(N\) steps is of order \(N^{-1/2}\) for \(d=1\) and of order \(1/\log N\) for \(d=2\); these are classical facts, recalled with references in \cite[Sec.~5]{alonjournal}. Before the first return, \(\pi(h_t)\) depends only on \(t\) and the current position, and it is zero after a return; there are \(O(N\cdot N^d)\) such pairs, each with at most four successors.
\end{proof}

Only the finite-horizon versions are covered explicitly. For the infinite-horizon versions, in which the target has probability one, Theorem~\ref{thm:coalition}(c) gives a rule, but not an explicit one.

\section{From discounted to long-run Nash payoffs}\label{sec:transfer}

\paragraph{The game.}
Consider a finite stochastic game with players \(1,\ldots,n\), a finite state set, finite action sets \(A_i(s)\), stage rewards \(r(s,a)\in[-R,R]^n\) and transitions \(q(\cdot\mid s,a)\). A state \(s\) is \emph{absorbing} if \(q(s\mid s,a)=1\) and \(r(s,a)=u(s)\) for all \(a\); the other states are \emph{live}. States and realized actions are publicly observed; mixing probabilities are not. A strategy of player \(i\) chooses at each public history a mixed action, and draws from it privately and independently of the other players; a deviating player may use any strategy, with any private randomization. There is no mediator. The public history after \(t\) stages is \(h_t=(s_1,a_1,\ldots,a_t,s_{t+1})\), so the outcome of a stage in the sense of Section~\ref{sec:attribution} is the next state. Let \(T\) be the number of stages played in live states before an absorbing state is reached, with \(T=\infty\) if none is reached. For a discount hazard \(\delta\in(0,1)\) put \(\beta=1-\delta\) and \(\beta^\infty=0\). The normalized discounted payoff and the expected average payoff over \(N\) stages are
\[
 \gamma^\delta_i=\Ee\Bigl[\sum_{t\ge1}\delta\beta^{t-1}r_i(s_t,a_t)\Bigr]=\Ee\Bigl[\sum_{t\le T}\delta\beta^{t-1}r_i(s_t,a_t)+\beta^Tu_i(s_{T+1})\Bigr],\qquad
 \gamma^N_i=\Ee\Bigl[\frac1N\sum_{t=1}^Nr_i(s_t,a_t)\Bigr],
\]
and the \emph{discounted absorption factor} of a profile is \(d^\delta=\Ee\,\beta^T\). All limits in \(\delta\) are along sequences \(\delta_k\to0\).

A vector \(w\) is a \emph{uniform equilibrium payoff} from a state \(s\) if for every \(\theta>0\) there are a profile \(\sigma\) from \(s\), an integer \(N_0\) and \(\delta_0>0\) such that for all \(N\ge N_0\), all \(\delta\le\delta_0\), every player \(i\) and every strategy \(\tau_i\): \(|\gamma^N(\sigma)-w|\le\theta\), \(|\gamma^\delta(\sigma)-w|\le\theta\), \(\gamma^N_i(\tau_i,\sigma_{-i})\le\gamma^N_i(\sigma)+\theta\) and \(\gamma^\delta_i(\tau_i,\sigma_{-i})\le\gamma^\delta_i(\sigma)+\theta\). The thresholds may depend on \(\theta\) and \(\sigma\), not on \(\tau_i\). The discounted conditions follow from the others: for every profile, \(\gamma^\delta=\sum_{N\ge1}\delta^2N\beta^{N-1}\gamma^N\), because \(\sum_{N\ge t}\delta^2\beta^{N-1}=\delta\beta^{t-1}\); the weights \(\delta^2N\beta^{N-1}\) sum to one and give total weight at most \(\delta^2N_0^2\) to \(N<N_0\). Hence, if the conditions on \(\gamma^N\) hold for all \(N\ge N_0\), the conditions on \(\gamma^\delta\) hold with \(\theta+2R\delta^2N_0^2\) in place of \(\theta\) (we use \(|w|\le R\)), so with \(2\theta\) in place of \(\theta\) for all \(\delta\le\delta_0\) if \(2R\delta_0^2N_0^2\le\theta\). Since \(\theta>0\) is arbitrary, it suffices to verify, for every \(\theta>0\), the conditions on \(\gamma^N\); below we verify only these.

The game is \emph{recursive} if live rewards are zero. Then the realized average over \(N\) stages equals \(u(s_{T+1})(N-T)^+/N\) if \(T<\infty\) and zero otherwise, so on every path it converges to the \emph{terminal payoff} \(g=u(s_{T+1})\ind_{\{T<\infty\}}\). A profile is a \emph{terminal \(\epsilon\)-Nash profile} from \(s\) if no player gains more than \(\epsilon\) in expected terminal payoff by a unilateral deviation; this is the undiscounted \(\epsilon\)-equilibrium of \cite[Definition~11.6]{solanbook}, at the state \(s\). Neyman's lim-average \(\epsilon\)-equilibrium from \(s\) \cite[Definition~1.1]{neyman} asks, for each deviation, for a coupling of the prescribed and deviating payoff streams and a partition into a part on which they agree and a part on which the expected upper average of the deviating stream is at most the expected lower average of the prescribed stream plus \(\epsilon\); with the whole space as the second part this is \(\Ee'[\limsup_N\bar r_N]\le\Ee[\liminf_N\bar r_N]+\epsilon\), where \(\bar r_N\) is the realized average (see the discussion of equation~(2) of \cite{neyman}, and \cite[Proposition~2.1]{neyman} for the general consequences). In a recursive game a profile is a lim-average \(\epsilon\)-equilibrium from \(s\) if and only if it is a terminal \(\epsilon\)-Nash profile from \(s\). Indeed, both streams converge to the terminal payoffs \(g\) and \(g'\). If the profile is terminal \(\epsilon\)-Nash, take the whole space as the second part. Conversely, on the part \(\Omega_=\) where the streams agree \(g'=g\), and on the other part \(\Omega_{\ne}\) the condition gives \(\Ee[g';\Omega_{\ne}]\le\Ee[g;\Omega_{\ne}]+\epsilon P(\Omega_{\ne})\), so \(\Ee g'\le\Ee g+\epsilon\).

\paragraph{The punishment estimate.}
For a player \(i\) and \(\delta\in(0,1]\), the \emph{discounted minmax} \(m_{i,\delta}\) is the unique solution of
\[
 m_{i,\delta}(s)=\min_{y\in\prod_{j\ne i}\Delta(A_j(s))}\ \max_{b\in A_i(s)}\Bigl[\delta r_i(s,y,b)+\beta\sum_{s'}q(s'\mid s,y,b)\,m_{i,\delta}(s')\Bigr],
\]
where \(y\) ranges over products of mixed actions of the other players and \(r_i(s,y,b)\), \(q(s'\mid s,y,b)\) are expectations under \(y\). The solution exists and is unique by the contraction argument; the minimum is attained because the expression is continuous on a compact set. At an absorbing state \(m_{i,\delta}(s)=u_i(s)\). This is equation~(11) of \cite{neyman} for the mixed extension of the game, and by Lemma~4.1 there \(\delta\mapsto m_{i,\delta}(s)\) is bounded and semialgebraic, so the limit \(m_i(s)=\lim_{\delta\to0}m_{i,\delta}(s)\) exists. We quote the following abstract estimate.

\emph{Lemma~4.5 of \cite{neyman} (``Mertens--Neyman estimate'').} Let \((\mathcal H_t)_{t\ge1}\) be a filtration, \(s_t\) be \(\mathcal H_t\)-measurable with values in a finite set, and \(\rho_t\) be uniformly bounded and \(\mathcal H_{t+1}\)-measurable. For each state \(s\) let \(v_\lambda(s)\) be bounded and semialgebraic in \(\lambda\in(0,1]\) with limit \(v_0(s)\). For each \(\eta\in(0,1)\) there are \(M>1\) and an integer \(N\), depending only on \(\eta\), a common bound on \(|\rho_t|\) and \(|v_\lambda|\), the functions \(v_\lambda\) themselves, and a fixed decreasing integrable function \(\psi\), with the following property. Put \(c_1=M\), \(\lambda_t=\psi(c_t)\) and \(c_{t+1}=\max\{M,c_t+\rho_t-v_{\lambda_t}(s_{t+1})+4\eta\}\). If \(\Ee[\lambda_t\rho_t+(1-\lambda_t)v_{\lambda_t}(s_{t+1})\mid\mathcal H_t]\ge v_{\lambda_t}(s_t)-\eta\lambda_t\) for all \(t\), then \(\Ee[\liminf_n\frac1n\sum_{t\le n}\rho_t\mid\mathcal H_1]\ge v_0(s_1)-5\eta\) and \(\Ee[\frac1n\sum_{t\le n}\rho_t\mid\mathcal H_1]\ge v_0(s_1)-5\eta\) for all \(n\ge N\).

The lemma is stated there for every stopping time; we use it at time one. Neyman attributes it to the proof of Mertens and Neyman \cite{mertensneyman} and to \cite[Lemma~1]{neyman2003}; the dependence of \(M\) and \(N\) is as in its proof. The preprint \cite{neyman} is recent. The classical source for the uniform minmax punishment in finite games with observed states and actions is Neyman \cite{neyman2003}.

\begin{lemma}[Uniform punishment]\label{lem:punish}
Fix a player \(i\) and \(\zeta>0\). There is an integer \(N_\zeta\), depending only on the game and \(\zeta\) (the same for all players), and for every state \(s\) a profile of the players other than \(i\), in which each of them draws privately and independently from a mixed action that depends only on the public history, such that for every strategy of \(i\), from \(s\),
\[
 \Ee\Bigl[\limsup_N\frac1N\sum_{t=1}^Nr_i(s_t,a_t)\Bigr]\le m_i(s)+\zeta,\qquad
 \Ee\Bigl[\frac1N\sum_{t=1}^Nr_i(s_t,a_t)\Bigr]\le m_i(s)+\zeta\quad(N\ge N_\zeta).
\]
The same bounds hold conditionally on any information of \(i\) available at the start.
\end{lemma}

\begin{proof}
Let \(\eta=\zeta/5\), and apply the estimate to \(\rho_t=-r_i(s_t,a_t)\) and \(v_\lambda=-m_{i,\lambda}\), with the resulting \(M\), \(N\), \(\psi\) and counter \(c_t\), and let \(N_\zeta\) be the largest of the integers \(N\) obtained in this way for the finitely many players (the second conclusion of the estimate holds for all \(n\ge N\), hence for all \(n\ge N_\zeta\)); the counter is a function of the public history, because realized rewards are determined by observed states and actions. At stage \(t\) the punishers play a product \(y_t\) attaining the minimum in the definition of \(m_{i,\lambda_t}(s_t)\). Let \(\mathcal H_t\) be generated by the public history before stage \(t\) and by all of player \(i\)'s private randomization (and any information of \(i\) at the start). Given \(\mathcal H_t\), the action \(b_t\) of \(i\) is determined, the punishers' fresh draws are independent of \(\mathcal H_t\) with law \(y_t\), and \(s_{t+1}\) follows \(q\). Hence
\begin{align*}
 \Ee[\lambda_tr_i(s_t,a_t)+(1-\lambda_t)m_{i,\lambda_t}(s_{t+1})\mid\mathcal H_t]
 &=\lambda_tr_i(s_t,y_t,b_t)+(1-\lambda_t)\sum_{s'}q(s'\mid s_t,y_t,b_t)m_{i,\lambda_t}(s')\\
 &\le m_{i,\lambda_t}(s_t),
\end{align*}
which is the hypothesis of the estimate for \((\rho,v)\) with no error term. The probability with which \(i\) mixes is neither observed nor needed. The conclusion of the estimate, with signs reversed, is the claim.
\end{proof}

\begin{lemma}[Lower guarantee]\label{lem:lower}
Fix a player \(i\), \(\zeta>0\), a state \(s\) and a profile of the other players from \(s\). Player \(i\) has a strategy that is pure given the public history and yields \(\Ee[\liminf_N\frac1N\sum_{t\le N}r_i(s_t,a_t)]\ge m_i(s)-\zeta\). In a recursive game this strategy has expected terminal payoff at least \(m_i(s)-\zeta\).
\end{lemma}

\begin{proof}
Let \(\eta=\zeta/5\) and apply the estimate to \(\rho_t=r_i(s_t,a_t)\), \(v_\lambda=m_{i,\lambda}\), with \(\mathcal H_t\) generated by the public history. Given \(\mathcal H_t\), the other players' current actions are independent with a product law \(y(h)\) that depends on the public history \(h\). At each stage \(i\) plays a pure \(b\) maximizing \(\lambda_tr_i(s_t,y(h),b)+(1-\lambda_t)\sum_{s'}q(s'\mid s_t,y(h),b)m_{i,\lambda_t}(s')\). This maximum is at least \(m_{i,\lambda_t}(s_t)\), the minimum over products \(y\) of the same maximum, so the hypothesis of the estimate holds and its first conclusion is the claim. In a recursive game the realized averages converge to the terminal payoff and are bounded by \(R\), so their expected limit is the expected terminal payoff.
\end{proof}

\paragraph{Continuation values.}
Fix \(\delta\) and a profile \(x\) from the initial state. For a public history \(h\) after \(t\) stages, let \(v_i(h)\) be \(i\)'s normalized discounted payoff of the continuation of \(x\) from \(h\) (counting stages from \(t+1\)), and \(U_i(h)\) the supremum of \(i\)'s normalized discounted payoff over \(i\)'s strategies against the continuation of \(x_{-i}\) from \(h\). Both are defined at every history, also at histories of probability zero under \(x\), because strategies are defined at all public histories. At an absorbing state \(U_i(h)=v_i(h)=u_i(s(h))\). Let \(y(h)\) be the product of the other players' mixed actions at \(h\).
\begin{enumerate}
\item[(B1)] For every pure action \(b\) of \(i\) at \(h\): \(U_i(h)\ge\delta r_i(s(h),y(h),b)+\beta\,\Ee_{y(h),b}[U_i(h')]\), where \(h'\) is the next history. Indeed, \(i\) can play \(b\) and then, at each of the finitely many next histories, a continuation within \(\xi\) of \(U_i(h')\); let \(\xi\to0\).
\item[(B2)] \(U_i(h)\ge m_{i,\delta}(s(h))\). Indeed, let \(i\) play at every later history \(h''\) a pure action maximizing \(\delta r_i(s(h''),y(h''),b)+\beta\,\Ee_{y(h''),b}[m_{i,\delta}(s')]\), where \(s'\) is the next state; by the definition of \(m_{i,\delta}\) as a minimum over products, this maximum is at least \(m_{i,\delta}(s(h''))\). Hence \(\sum_{l\le t}\delta\beta^{l-1}r_i+\beta^tm_{i,\delta}(s_{t+1})\) is a submartingale, and its limit, the payoff of this strategy, has expectation at least \(m_{i,\delta}(s(h))\).
\item[(B3)] At the initial history, \(U_i(h_0)\le\gamma^\delta_i(x)+\epsilon\) if \(x\) is \(\epsilon\)-Nash for \(\gamma^\delta\), and \(U_i\ge v_i\) everywhere.
\item[(B4)] For every \(t\), \(\beta^t\,\Ee_x[U_i(h_t)-v_i(h_t)]\le\epsilon\). Indeed, the deviation that follows \(x_i\) for \(t\) stages and then plays, at each \(h_t\), a continuation within \(\xi\) of \(U_i(h_t)\), gains \(\beta^t\Ee_x[U_i(h_t)-v_i(h_t)]-\beta^t\xi\), because play up to \(t\) is unchanged. In particular \(\beta^tP_x(h)(U_i(h)-v_i(h))\le\epsilon\) for each \(h\) after \(t\) stages.
\end{enumerate}

\begin{lemma}[Zero payoff from a profile that never absorbs]\label{lem:zero}
Let the game be recursive, \(s_1\) an initial state, and \(x^*\) a profile from \(s_1\) such that \(P_{x^*}(T<\infty)=0\) and
\begin{equation}\label{eq:noquit}
 \Ee_{x^*_{-i}(h),b}\bigl[m_i(s')\bigr]=\sum_{a_{-i}}x^*_{-i}(a_{-i}\mid h)\sum_{s'}q\bigl(s'\mid s(h),(b,a_{-i})\bigr)m_i(s')\le0
\end{equation}
for every public history \(h\) with \(P_{x^*}(h)>0\), every player \(i\) and every \(b\in A_i(s(h))\). Then \(0\) is a uniform equilibrium payoff from \(s_1\). More precisely, for each \(\theta>0\) the profile \(\sigma^\theta\) below never absorbs and pays zero under prescribed play, and every unilateral deviation has expected average at most \(\theta\) over every \(N\ge N_\theta\) stages, where \(N_\theta\) depends only on the game and \(\theta\), and expected upper average at most \(\theta\).
\end{lemma}

\begin{proof}
Let \(\zeta=\theta/2\). The profile \(\sigma^\theta\): follow \(x^*\) as long as every realized action lies in the support of the prescribed mixed action at its history; at the first stage \(t\) at which some action does not, let \(j\) be the least index among the players whose action does not, and from stage \(t+1\) let the players other than \(j\) play the profile of Lemma~\ref{lem:punish} for \(j\) from \(s_{t+1}\), with tolerance \(\zeta\) and stages counted from \(t+1\); \(j\) plays a fixed action. Under prescribed play every history reached has positive \(P_{x^*}\)-probability, so play never absorbs and every reward is zero.

Let \(i\) deviate. The other players' actions lie in their supports almost surely. Before \(i\)'s first action outside its support, every history reached has positive \(P_{x^*}\)-probability, by induction, and is live, because \(P_{x^*}(T<\infty)=0\); so rewards are zero up to and including the stage \(t\) of that action. Let \(h_{t-1}\) be the public history before stage \(t\); it has positive \(P_{x^*}\)-probability. Given \(h_{t-1}\) and \(i\)'s action \(b\) at stage \(t\), the other players' actions have law \(x^*_{-i}(h_{t-1})\) and \(s_{t+1}\) follows \(q\), so \eqref{eq:noquit} at \(h=h_{t-1}\) gives \(\Ee[m_i(s_{t+1})\mid h_{t-1},b]\le0\). From stage \(t+1\), if \(s_{t+1}\) is absorbing the rewards equal \(u_i(s_{t+1})=m_i(s_{t+1})\); otherwise Lemma~\ref{lem:punish} applies, conditionally on everything \(i\) knows. In both cases, for \(N-t\ge N_\zeta\) the conditional expected sum of the rewards of stages \(t+1,\ldots,N\) is at most \((N-t)(m_i(s_{t+1})+\zeta)\), whose expectation given \((h_{t-1},b)\) is at most \((N-t)\zeta\); for \(N-t<N_\zeta\) the sum is at most \(RN_\zeta\). Hence the expected average over \(N\) stages is at most \(\zeta+RN_\zeta/N\le\theta\) for \(N\ge N_\theta=\lceil2RN_\zeta/\theta\rceil\). The expected upper average is at most \(\Ee[m_i(s_{t+1})+\zeta]\le\zeta\) on \(\{t<\infty\}\) and zero otherwise. Since prescribed play pays zero at every horizon, the conditions of a uniform equilibrium payoff hold with tolerance \(\theta\).
\end{proof}

\begin{theorem}[Transfer at the endpoints]\label{thm:endpoints}
Let \(\delta_k\to0\), let \(x^k\) be an \(\epsilon_k\)-Nash profile for \(\gamma^{\delta_k}\) from the initial state \(s_1\), with \(\epsilon_k\to0\), possibly depending on the whole public history, and let \(v^k=\gamma^{\delta_k}(x^k)\) and \(d^k=\Ee_{x^k}\beta_k^T\).
\begin{enumerate}
\item[(a)] If \(d^k\to1\), every limit point \(w\) of \((v^k)\) is a uniform equilibrium payoff from \(s_1\). For every \(\theta>0\) the profile constructed in the proof is also a lim-average \(\theta\)-equilibrium from \(s_1\) in the sense of \cite[Definition~1.1]{neyman}.
\item[(b)] If the game is recursive and \(d^k\to0\), then \(0\) is a uniform equilibrium payoff from \(s_1\), through profiles that never absorb and pay zero under prescribed play.
\end{enumerate}
Neither part assumes stationary discounted profiles.
\end{theorem}

The finite-horizon counterpart of (a) is proved by the same construction in \cite[\nolinkurl{archive/fast-exit.md}]{cowgill}. For stationary profiles in absorbing games the distinction according to the limit of the discounted absorption weight is classical \cite{vt,solan1999}.

\begin{proof}
\emph{(a).} Pass to a subsequence with \(v^k\to w\) and fix \(k\); write \(\delta,\beta,x,\epsilon,v,d\) without the index. Put \(\alpha=\max\{\sqrt{1-d},\sqrt\delta\}\le1\) and \(H=\lceil\alpha/\delta\rceil\). Then \(\delta H\le\alpha+\delta\to0\). On \(\{T>H\}\) we have \(1-\beta^T\ge1-\beta^{H+1}\ge1-e^{-\alpha}\ge\alpha/2\), so by Markov's inequality \(p:=P_x(T>H)\le2(1-d)/\alpha\le2\sqrt{1-d}\to0\). Let \(\mu=\max_s|m_i(s)-m_{i,\delta}(s)|\) (maximum also over \(i\)); \(\mu\to0\).

The profile \(\sigma\), for a tolerance \(\zeta\in(0,R]\): follow \(x\) for \(H\) stages. If an absorbing state is reached, nothing more matters. If the state after \(H\) stages is live, apply to the event \(\{T>H\}\), which depends on the first \(H\) stages, the deterministic rule of Theorem~\ref{thm:coalition} with reference law \(x\) (the support rule if \(p=0\)); from stage \(H+1\) the players other than the named player \(j\) play the profile of Lemma~\ref{lem:punish} for \(j\) from the current state, with tolerance \(\zeta\), and \(j\) plays a fixed action. The rule uses only the public history and the commonly known profile \(x\), so the punishers agree on \(j\) without a public randomizing device.

\emph{Deviations.} Let \(i\) use any strategy, and write \(P'\) for the resulting law. Through stage \(H\) the other players follow \(x_{-i}\), which is defined at all histories. Let \(\kappa=\min\{T,H\}\). By (B1), and because \(i\)'s current draw is independent of the others' current draws given the past, \(\sum_{l\le t}\delta\beta^{l-1}r_i(s_l,a_l)+\beta^tU_i(h_t)\) is a \(P'\)-supermartingale for \(t\le\kappa\). By (B3), optional stopping at \(\kappa\), and the bounds \(|\sum_{l\le\kappa}\delta\beta^{l-1}r_i|\le R(1-\beta^H)\le R\delta H\) and \(|U_i-\beta^\kappa U_i|\le R\delta H\),
\begin{equation}\label{eq:stopped}
 \Ee'[U_i(h_\kappa)]\le v_i+\epsilon+2R\delta H .
\end{equation}
Let \(N\ge H+N_\zeta\) and let \(\bar r_N\) be \(i\)'s realized average over \(N\) stages. The first \(\kappa\) stages contribute at most \(RH/N\) in absolute value. Three cases arise at \(h_\kappa\). (i) Absorption by stage \(H\): the later rewards equal \(u_i(s_{T+1})=U_i(h_\kappa)\), so \(\bar r_N\le U_i(h_\kappa)+2RH/N\). (ii) Survival and \(i\) named: by Lemma~\ref{lem:punish}, conditionally on \(h_H\) and on \(i\)'s information, the expected sum of the rewards of stages \(H+1,\ldots,N\) is at most \((N-H)(m_i(s_{H+1})+\zeta)\le N(m_i(s_{H+1})+\zeta)+RH\), and \(m_i(s_{H+1})\le m_{i,\delta}(s_{H+1})+\mu\le U_i(h_H)+\mu\) by (B2); so the conditional expectation of \(\bar r_N\) is at most \(U_i(h_\kappa)+\mu+\zeta+2RH/N\). (iii) Survival and another player named: \(\bar r_N\le R\le U_i(h_\kappa)+2R\); by Proposition~\ref{prop:aggregate} with \(k=1\) (or by Theorem~\ref{thm:coalition}(c) if \(p=0\)) this has \(P'\)-probability at most \(\sqrt{(n-1)p}\). With \eqref{eq:stopped},
\begin{equation}\label{eq:fastdev}
 \gamma^N_i(\tau_i,\sigma_{-i})\le v_i+\epsilon+2R\delta H+\mu+\zeta+2R\sqrt{(n-1)p}+2RH/N .
\end{equation}
The same cases, with the upper limit of Lemma~\ref{lem:punish}, give \(\Ee'[\limsup_N\bar r_N]\le v_i+\epsilon+2R\delta H+\mu+\zeta+2R\sqrt{(n-1)p}\).

\emph{Prescribed play.} Under \(\sigma\) play agrees with \(x\) through stage \(H\), and survival has probability \(p\). On \(\{T\le H\}\), \(\bar r_N\) differs from \(u_i(s_{T+1})\) by at most \(2RH/N\). Moreover \(|v_i-\Ee_x[u_i(s_{T+1})\ind_{\{T<\infty\}}]|\le2R(1-d)\), because \(|\sum_{t\le T}\delta\beta^{t-1}r_i|\le R(1-\beta^T)\) and \(|\beta^Tu_i-u_i\ind_{\{T<\infty\}}|\le R(1-\beta^T)\), and the absorbing payoff after stage \(H\) has expectation at most \(Rp\) in absolute value. Hence
\begin{equation}\label{eq:fasthonest}
 |\gamma^N_i(\sigma)-v_i|\le2R(1-d)+2Rp+2RH/N,\qquad \Ee_\sigma[\liminf_N\bar r_N]\ge v_i-2R(1-d)-2Rp .
\end{equation}
(The strategy of a falsely named player during punishment is immaterial here; it matters only on an event of probability at most \(p\).)

\emph{Conclusion.} Given \(\theta>0\), choose \(k\) so large that \(|v-w|\le\theta/4\) and \(\epsilon+2R\delta H+\mu+2R\sqrt{(n-1)p}+2R(1-d)+2Rp\le\theta/4\); then \(\zeta=\theta/4\) and \(N_0\ge H+N_\zeta\) with \(4RH/N_0\le\theta/4\). By \eqref{eq:fastdev} and \eqref{eq:fasthonest}, for all \(N\ge N_0\), every \(i\) and every \(\tau_i\), \(\gamma^N_i(\tau_i,\sigma_{-i})\le\gamma^N_i(\sigma)+\theta\) and \(|\gamma^N(\sigma)-w|\le\theta\). The discounted conditions follow by the Abel identity above. The two bounds on the upper and lower averages give \(\Ee'[\limsup\bar r_N]\le\Ee_\sigma[\liminf\bar r_N]+\theta\), which is Neyman's condition with the whole space as the second part, from \(s_1\).

\emph{(b).} Live rewards are zero. There are countably many public histories and finitely many actions at each, so a diagonal subsequence has \(x^k(h)\to x^*(h)\) for every \(h\); then \(P_{x^k}(h)\to P_{x^*}(h)\) for every finite history \(h\). Let \(h\) have \(t\) stages, positive \(P_{x^*}\)-probability, and a live last state. The conditional discounted absorption factor \(d_k(h)=\Ee_{x^k}[\beta_k^{T-t}\mid h]\) satisfies \(d^k\ge P_{x^k}(h)\beta_k^t d_k(h)\), so \(d_k(h)\to0\); since live rewards are zero, \(|v^k_i(h)|\le Rd_k(h)\to0\). By (B4), \(0\le U^k_i(h)-v^k_i(h)\le\epsilon_k/(\beta_k^tP_{x^k}(h))\to0\), so \(U^k_i(h)\to0\). By (B1) with zero live reward and (B2), \(U^k_i(h)\ge\beta_k\Ee_{x^k_{-i}(h),b}[U^k_i(h')]\ge\beta_k\Ee_{x^k_{-i}(h),b}[m_{i,\delta_k}(s')]\) for every \(b\); letting \(k\to\infty\) gives \eqref{eq:noquit}. If a history \(h\) of \(t\) stages ending in an absorbing state had \(P_{x^*}(h)>0\), then \(d^k\ge\beta_k^tP_{x^k}(h)\to P_{x^*}(h)>0\), a contradiction; so \(P_{x^*}(T<\infty)=0\). Lemma~\ref{lem:zero} completes the proof.
\end{proof}

\paragraph{Mixtures without a critical timescale.}
\begin{proposition}[Mixtures]\label{prop:mixture}
Let the game be recursive, and let \(\delta_k\to0\) and \(x^k\) be as in Theorem~\ref{thm:endpoints}. If \(P_{x^k}(a'\le\delta_kT\le b')\to0\) for all \(0<a'<b'<\infty\), then every limit point of \((v^k)\) is a uniform equilibrium payoff from \(s_1\).
\end{proposition}

\begin{proof}
For a profile \(\sigma\) from a state \(s\) and a hazard \(\delta\), let \(d_\delta(\sigma)=\Ee_\sigma\beta^T\) and \(\mathrm{reg}_{i,\delta}(\sigma)=\sup_{\tau_i}\gamma^\delta_i(\tau_i,\sigma_{-i})-\gamma^\delta_i(\sigma)\ge0\). Let \(Z\) be the set of states \(s\) for which there are \(\delta_l\to0\) and profiles \(\sigma_l\) from \(s\) with \(\max_i\mathrm{reg}_{i,\delta_l}(\sigma_l)\to0\) and \(d_{\delta_l}(\sigma_l)\to0\). By Theorem~\ref{thm:endpoints}(b) and its proof, for every \(s\in Z\) and \(\theta'>0\) there is a profile from \(s\) that never absorbs and pays zero under prescribed play, under which every deviation has expected average at most \(\theta'\) over every \(N\ge N'\) stages, with \(N'\) depending only on the game and \(\theta'\). For \(s\notin Z\) there are \(c_s>0\) and \(\delta_s>0\) such that \(d_\delta(\sigma)+\max_i\mathrm{reg}_{i,\delta}(\sigma)\ge c_s\) for every profile \(\sigma\) from \(s\) and every \(\delta<\delta_s\): otherwise there would be \(\delta_l<1/l\) and \(\sigma_l\) with \(d_{\delta_l}(\sigma_l)+\max_i\mathrm{reg}_{i,\delta_l}(\sigma_l)<1/l\), which would place \(s\) in \(Z\). Let \(c=\min_{s\notin Z}c_s\) and \(\bar\delta=\min_{s\notin Z}\delta_s\) (or \(c=\bar\delta=1\) if every state is in \(Z\)).

Fix \(k\) with \(\delta_k<\bar\delta\) and drop the index. Let \(X=\beta^T\) (so \(X=0\) if \(T=\infty\)) and \(b_\delta=\Ee[X(1-X)]\). For \(0<a'<b'\), we have \(X(1-X)\le1-X\le\delta T\le a'\) on \(\{\delta T<a'\}\), \(X(1-X)\le e^{-\delta T}\le e^{-b'}\) on \(\{\delta T>b'\}\), and \(X(1-X)\le1/4\) otherwise; so \(\limsup b_\delta\le a'+e^{-b'}\) for all such \(a',b'\), and \(b_\delta\to0\). Put \(\eta=\max\{\sqrt{b_\delta},\sqrt\delta\}\) and \(H=\lfloor\log(1-\eta)/\log\beta\rfloor\). Then \(\beta^H\ge1-\eta>\beta^{H+1}\), so \(\beta^{-H}\le1/(1-\eta)\to1\), and \(\delta H\le\delta\log(1-\eta)/\log(1-\delta)\le\log(1/(1-\eta))\to0\), using \(-\log(1-\delta)\ge\delta\). On \(\{T>H\}\), \(X\le\beta^{H+1}<1-\eta\), so \(X<X(1-X)/\eta\) and \(\Ee[X\ind_{\{T>H\}}]\le b_\delta/\eta\le\sqrt{b_\delta}\).

For a history \(h\) after \(H\) stages with a live last state, let \(d(h)=\Ee_x[\beta^{T-H}\mid h]\) and \(g_i(h)=U_i(h)-v_i(h)\ge0\). The continuation of \(x\) from \(h\) is a profile from \(s(h)\) with discounted absorption factor \(d(h)\) and regrets \(g_i(h)\). By the tower property, \(\Ee_x[\ind_{\{T>H\}}d(h_H)]=\beta^{-H}\Ee[X\ind_{\{T>H\}}]\le\beta^{-H}\sqrt{b_\delta}\), and by (B4), \(\Ee_x[\ind_{\{T>H\}}g_i(h_H)]\le\beta^{-H}\epsilon\). By the separation and Markov's inequality,
\[
 P_x\bigl(T>H,\ s(h_H)\notin Z\bigr)\le c^{-1}\beta^{-H}\bigl(\sqrt{b_\delta}+n\epsilon\bigr)\to0 .
\]
Let \(r_\delta=(\beta^{-H}\sqrt{b_\delta})^{1/2}+\delta\); then \(P_x(T>H,\ d(h_H)>r_\delta)\le\beta^{-H}\sqrt{b_\delta}/r_\delta\le r_\delta\to0\). Let \(E\) be the event that \(T>H\) and, in addition, \(s(h_H)\notin Z\) or \(d(h_H)>r_\delta\); and let \(p=P_x(E)\to0\). Call the other survivors \emph{good}; at a good survivor \(s(h_H)\in Z\) and \(d(h_H)\le r_\delta\).

The profile \(\sigma\), for tolerances \(\zeta\in(0,R]\) and \(\theta'>0\): follow \(x\) for \(H\) stages. On \(E\), apply the deterministic rule of Theorem~\ref{thm:coalition} to \(E\), which depends on the first \(H\) stages (the support rule if \(p=0\)), and punish the named player as in Theorem~\ref{thm:endpoints}(a). At a good survivor, play from stage \(H+1\) the zero-payoff profile from \(s(h_H)\) with tolerance \(\theta'\).

\emph{Deviations.} Let \(i\) deviate, \(\kappa=\min\{T,H\}\) and \(N\ge H+\max\{N_\zeta,N'\}\). As in \eqref{eq:stopped}, with zero live rewards, \(\Ee'[U_i(h_\kappa)]\le v_i+\epsilon+R\delta H\). The first \(\kappa\) stages pay zero. The cases are: absorption by \(H\), with \(\bar r_N\le U_i(h_\kappa)+RH/N\); \(E\) with \(i\) named, with conditional expectation of \(\bar r_N\) at most \(U_i(h_H)+\mu+\zeta+RH/N\), as in Theorem~\ref{thm:endpoints}(a); \(E\) with another player named, with \(\bar r_N\le U_i(h_H)+2R\), of probability at most \(\sqrt{(n-1)p}\); and a good survivor, where the conditional expected sum of the rewards of stages \(H+1,\ldots,N\) is at most \((N-H)\theta'\), so the conditional expectation of \(\bar r_N\) is at most \(\theta'\). At a good survivor, \(U_i(h_H)\ge v_i(h_H)\ge-Rd(h_H)\ge-Rr_\delta\), because live rewards vanish and so \(|v_i(h)|\le Rd(h)\); this bound holds at the history itself, whatever its probability under \(x\). So in this case the conditional expectation of \(\bar r_N\) is at most \(U_i(h_H)+Rr_\delta+\theta'\). Altogether
\[
 \gamma^N_i(\tau_i,\sigma_{-i})\le v_i+\epsilon+R\delta H+\mu+\zeta+\theta'+Rr_\delta+2R\sqrt{(n-1)p}+2RH/N .
\]

\emph{Prescribed play.} Write \(v_i=\Ee_x[\beta^Tu_i(s_{T+1});T\le H]+\beta^H\Ee_x[\ind_{\{T>H\}}v_i(h_H)]\). The second term is at most \(R\beta^{-H}\sqrt{b_\delta}\) in absolute value, since \(|v_i(h)|\le Rd(h)\). Under \(\sigma\), the average over \(N\) stages is \(u_i(s_{T+1})(N-T)/N\) on \(\{T\le H\}\), zero at good survivors, and at most \(R\) in absolute value on \(E\). Hence \(|\gamma^N_i(\sigma)-v_i|\le R\delta H+RH/N+Rp+R\beta^{-H}\sqrt{b_\delta}\).

Given \(\theta>0\) and a limit point \(w\), pass to a subsequence with \(v^k\to w\) and choose \(k\) so large that \(|v-w|\le\theta/4\) and \(\epsilon+2R\delta H+\mu+Rr_\delta+2R\sqrt{(n-1)p}+Rp+R\beta^{-H}\sqrt{b_\delta}\le\theta/4\); then put \(\zeta=\theta'=\theta/8\) and choose \(N_0\ge H+\max\{N_\zeta,N'\}\) with \(3RH/N_0\le\theta/4\). For \(N\ge N_0\), every \(i\) and every \(\tau_i\), the two bounds above give \(\gamma^N_i(\tau_i,\sigma_{-i})\le\gamma^N_i(\sigma)+3\theta/4\) and \(|\gamma^N(\sigma)-w|\le3\theta/4\); the discounted conditions follow by the Abel identity.
\end{proof}

\paragraph{Terminal and uniform equilibrium payoffs in recursive games.}
The equality in the next corollary is proved, for finite recursive games with signed rewards and several live states, in the note \nolinkurl{archive/recursive-uniformization.md} of the public repository \cite{cowgill}, by a different construction: a statistical alarm, blame by the single-deviator rule of Alon et al.\ on the alarm event, and minmax punishments. We give a proof through Theorem~\ref{thm:coalition} and the argument of Proposition~\ref{prop:mixture}, and we add the statement on the exit law; the coupling of prescribed play with the original profile in the proof of \cite{cowgill} gives the same conclusion for its construction. The positive case with one live state is in \cite[Remark~2.9]{solanvieille}. For an initial state \(s\), let \(W(s)\) be the set of vectors \(w\) for which there are \(\epsilon_k\to0\) and terminal \(\epsilon_k\)-Nash profiles \(\sigma_k\) from \(s\) whose expected terminal payoffs tend to \(w\).

\begin{corollary}[Terminal and uniform payoffs; \cite{cowgill}]\label{cor:terminal}
In a finite recursive game, for every initial state \(s\), \(W(s)\) equals the set of uniform equilibrium payoffs from \(s\). For the inclusion of \(W(s)\), the profiles can be chosen so that, under prescribed play, the law of the pair (absorption time, absorbing state), with an atom for no absorption, differs in total variation from that of the given profiles \(\sigma_k\) by \(o(1)\) as \(k\to\infty\).
\end{corollary}

\begin{proof}
\emph{Terminal continuation values.} For a profile \(\sigma\) and a public history \(h\), let \(v^T_i(h)\) be the expected terminal payoff of the continuation of \(\sigma\) from \(h\), \(U^T_i(h)\) the supremum of \(i\)'s expected terminal payoff against the continuation of \(\sigma_{-i}\) from \(h\), and \(a(h)\) the probability that the continuation absorbs. As in (B1), \(U^T_i(h)\ge\Ee_{y(h),b}[U^T_i(h')]\) for every pure \(b\), since the terminal payoff does not depend on a finite prefix before absorption. By Lemma~\ref{lem:lower} applied to the continuation from \(h\), \(U^T_i(h)\ge m_i(s(h))-\zeta\) for every \(\zeta>0\), so
\begin{equation}\label{eq:termminmax}
 U^T_i(h)\ge m_i(s(h)).
\end{equation}
Also \(U^T_i\ge v^T_i\), \(|v^T_i(h)|\le Ra(h)\), and if \(\sigma\) is terminal \(\epsilon\)-Nash from \(s\), then \(U^T_i(h_0)\le v^T_i(h_0)+\epsilon\) and, as in (B4) without discount, \(\Ee_\sigma[U^T_i(h_t)-v^T_i(h_t)]\le\epsilon\) for every \(t\).

\emph{States with a non-absorbing limit.} Let \(Z'\) be the set of states \(s\) from which there are terminal \(\epsilon_l\)-Nash profiles \(\sigma_l\) with \(\epsilon_l\to0\) and \(P_{\sigma_l}(T<\infty)\to0\). For \(s\in Z'\) take a diagonal subsequence with \(\sigma_l(h)\to x^*(h)\) at every history. Let \(P_{x^*}(h)>0\). Then \(P_{\sigma_l}(h)\to P_{x^*}(h)\), the conditional regret \(U^T_{l,i}(h)-v^T_{l,i}(h)\le\epsilon_l/P_{\sigma_l}(h)\to0\), and the conditional absorption probability \(a_l(h)\le P_{\sigma_l}(T<\infty)/P_{\sigma_l}(h)\to0\), so \(v^T_{l,i}(h)\to0\) and \(U^T_{l,i}(h)\to0\). For every \(b\), \(U^T_{l,i}(h)\ge\Ee_{\sigma_{l,-i}(h),b}[U^T_{l,i}(h')]\ge\Ee_{\sigma_{l,-i}(h),b}[m_i(s')]\) by \eqref{eq:termminmax}, and the limit gives \eqref{eq:noquit}. A history ending in an absorbing state with positive \(P_{x^*}\)-probability would give \(\liminf_lP_{\sigma_l}(T<\infty)>0\); so \(P_{x^*}(T<\infty)=0\). By Lemma~\ref{lem:zero}, from every \(s\in Z'\) and for every \(\theta'>0\) there is a profile that never absorbs and pays zero under prescribed play, under which every deviation has expected average at most \(\theta'\) over every \(N\ge N'\) stages. For \(s\notin Z'\) there is \(c'_s>0\) with \(P_\sigma(T<\infty)+\max_i\mathrm{reg}^T_i(\sigma)\ge c'_s\) for every profile \(\sigma\) from \(s\), where \(\mathrm{reg}^T_i\) is the terminal regret: otherwise there would be profiles \(\sigma_l\) from \(s\) with \(P_{\sigma_l}(T<\infty)+\max_i\mathrm{reg}^T_i(\sigma_l)<1/l\), which would place \(s\) in \(Z'\). Let \(c'=\min_{s\notin Z'}c'_s\) (or \(c'=1\) if every state is in \(Z'\)).

\emph{\(W(s)\) is contained in the uniform equilibrium payoffs.} Let \(\sigma_k\) be terminal \(\epsilon_k\)-Nash from \(s\) with payoffs \(v^T_k\to w\). Fix \(k\). Since \(P_{\sigma_k}(H<T<\infty)\to0\) as \(H\to\infty\), choose \(H\) with \(P_{\sigma_k}(H<T<\infty)\le1/k\). At a history \(h\) after \(H\) stages with a live last state, the continuation of \(\sigma_k\) is a profile from \(s(h)\) with absorption probability \(a(h)\) and terminal regrets \(g_i(h)=U^T_i(h)-v^T_i(h)\). Then \(\Ee[\ind_{\{T>H\}}a(h_H)]=P_{\sigma_k}(H<T<\infty)\le1/k\) and \(\Ee[\ind_{\{T>H\}}g_i(h_H)]\le\epsilon_k\). With \(r_k=k^{-1/2}\), let \(E_k\) be the event that \(T>H\) and, in addition, \(s(h_H)\notin Z'\) or \(a(h_H)>r_k\); by Markov's inequality \(p_k=P_{\sigma_k}(E_k)\le(1/k+n\epsilon_k)/c'+k^{-1/2}\to0\). The profile \(\sigma\): follow \(\sigma_k\) for \(H\) stages; on \(E_k\) name a player by the deterministic rule of Theorem~\ref{thm:coalition} (the support rule if \(p_k=0\)) and punish as in Lemma~\ref{lem:punish} with tolerance \(\zeta\); at the other survivors (good survivors, where \(s(h_H)\in Z'\) and \(a(h_H)\le r_k\)) play the zero-payoff profile from \(s(h_H)\) with tolerance \(\theta'\).

Let \(i\) deviate, \(\kappa=\min\{T,H\}\) and \(N\ge H+\max\{N_\zeta,N'\}\). By the supermartingale property of \(U^T_i(h_t)\) through \(H\), \(\Ee'[U^T_i(h_\kappa)]\le v^T_{k,i}+\epsilon_k\), with no discount loss. The cases are as in Proposition~\ref{prop:mixture}: after absorption by \(H\), \(\bar r_N\le U^T_i(h_\kappa)+RH/N\); on \(E_k\) with \(i\) named, the conditional expectation of \(\bar r_N\) is at most \(m_i(s_{H+1})+\zeta+RH/N\le U^T_i(h_H)+\zeta+RH/N\), by \eqref{eq:termminmax}; on \(E_k\) with another player named, \(\bar r_N\le U^T_i(h_H)+2R\) with probability at most \(\sqrt{(n-1)p_k}\); at a good survivor the conditional expectation of \(\bar r_N\) is at most \(\theta'\le U^T_i(h_H)+Rr_k+\theta'\), since \(U^T_i(h_H)\ge v^T_i(h_H)\ge-Ra(h_H)\ge-Rr_k\). Hence
\[
 \gamma^N_i(\tau_i,\sigma_{-i})\le v^T_{k,i}+\epsilon_k+\zeta+\theta'+Rr_k+2R\sqrt{(n-1)p_k}+RH/N .
\]
Under prescribed play, \(\sigma\) agrees with \(\sigma_k\) through \(H\); on \(\{T\le H\}\) the average differs from the terminal payoff by at most \(RH/N\), good survivors pay zero, \(E_k\) has probability \(p_k\), and under \(\sigma_k\) the terminal payoff after \(H\) has expectation at most \(R/k\) in absolute value. So \(|\gamma^N_i(\sigma)-v^T_{k,i}|\le RH/N+Rp_k+R/k\). Choosing \(k\) with \(|v^T_k-w|\le\theta/4\) and \(\epsilon_k+Rr_k+2R\sqrt{(n-1)p_k}+Rp_k+R/k\le\theta/4\), then \(\zeta=\theta'=\theta/8\), then \(N_0\ge H+\max\{N_\zeta,N'\}\) with \(2RH/N_0\le\theta/4\), gives the conditions of a uniform equilibrium payoff for \(w\), the discounted ones by the Abel identity.

\emph{Exit law.} Couple prescribed play under \(\sigma\) and under \(\sigma_k\) so that the first \(H\) stages coincide. The pair (absorption time, absorbing state) is then the same on \(\{T\le H\}\) and at good survivors at which \(\sigma_k\) never absorbs, since \(\sigma\) never absorbs there. It can differ only on \(\{H<T<\infty\}\cup E_k\), so the total variation distance is at most \(1/k+p_k\to0\).

\emph{The uniform equilibrium payoffs are contained in \(W(s)\).} Let \(w\) be a uniform equilibrium payoff and \(\sigma\) a witness for tolerance \(\theta\). For a fixed deviation \(\tau_i\), the realized averages converge on every path to the terminal payoff and are bounded by \(R\), so by bounded convergence the expected terminal payoffs are \(\lim_N\gamma^N(\sigma)\) and \(\lim_N\gamma^N_i(\tau_i,\sigma_{-i})\le\lim_N\gamma^N_i(\sigma)+\theta\). Thus \(\sigma\) is terminal \(\theta\)-Nash from \(s\) with terminal payoff within \(\theta\) of \(w\), and letting \(\theta\to0\) gives \(w\in W(s)\).
\end{proof}

\paragraph{The same profile need not work.}
The following example is adapted from the note \nolinkurl{archive/recursive-uniformization.md} of the repository \cite{cowgill}. Two players; live states \(s_0\) and \(s_1\); absorbing states \(A^+\) and \(A^-\) with rewards \((1,0)\) and \((-1,0)\). Player 2's reward is zero everywhere. In \(s_0\) player 1 chooses Wait (stay in \(s_0\)) or Enter, and player 2 has one action; after Enter, nature moves to \(A^+\) or to \(s_1\) with probability \(1/2\) each. In \(s_1\) player 2 chooses Stay or Stop (move to \(A^-\)), and player 1 has one action. The prescribed profile from \(s_0\): player 1 always waits; if Enter occurred at stage \(t\), player 2 stays in \(s_1\) and stops at stage \(\max\{t+1,t^2\}\). Every strategy of player 1 has expected terminal payoff zero, since an entry at any finite stage leads to \(+1\) and to \(-1\) with probability \(1/2\) each; player 2 is indifferent. So the profile is an exact terminal equilibrium with payoff zero. At horizon \(N\ge4\), entering at \(t=\lceil\sqrt N\rceil\) gives the \(-1\) only after stage \(t^2\ge N\), and the expected average is \((N-t)/(2N)\ge1/2-(\sqrt N+1)/(2N)\), so the same profile is not a uniform \(\theta\)-equilibrium for any \(\theta<1/2\). Prescribed play never reaches \(s_1\). If instead player 2 stops at once in \(s_1\), which is the punishment at the minmax level \(m_1(s_1)=-1\) used in the proofs above, then entering at any stage gains at most \(1/(2N)\) at horizon \(N\). The example has two live states, so it is outside the class of \cite[Theorem~11.8]{solanbook}. Neyman \cite[Remark~4.7]{neyman} gives a related example in which a lim-average approximate equilibrium lets a player gain at arbitrarily large horizons by following the prescribed strategy until a predictable period of low payoffs and then securing the minmax level.

\section{Every interior absorption level can fail}\label{sec:counter}

For an intermediate level \(c\in(0,1)\), discounted absorption mass alone does not guarantee payoff transfer. The following family makes the obstruction hold on every sequence of stationary discounted equilibria, not only on one selected sequence.

\paragraph{The game \(\Gamma_c\).}
Players are indexed modulo \(3\). Choose \(0<b<a<D\) with \(S:=a+b+D=3a/c\); for example \(a=1\), \(b=1/2\), \(D=3/c-3/2\), for which \(D>3/2>a\) for every \(c\in(0,1)\), and rational \(c\) gives rational data. There is one live state, in which each player chooses Continue or Quit. If nobody quits, play stays in the live state with reward zero. If the set \(A\) of quitters is nonempty, play absorbs with the reward vector \(r(A)\) forever: for a solo quit \(A=\{j\}\), player \(j\) gets \(a\), player \(j+1\) gets \(D\) and player \(j+2\) gets \(b\); for a pair \(A=\{j,j+1\}\), player \(j\) gets \(a\), player \(j+1\) gets \(b\) and player \(j+2\) gets \(D\); if all three quit, each gets \(S/3\). The solo rows are \((a,D,b)\) and its rotations, the pair rows are \((a,b,D)\) and its rotations; every row sums to \(S\), and all rewards are positive. The game is recursive with one live state. The solo-quit rows follow the cyclic pattern of the three-player quitting game of Flesch, Thuijsman and Vrieze \cite{ftv}, whose solo rows are \((1,3,0)\) and its rotations; their pair and triple rows differ from ours. We use the inequalities
\begin{equation}\label{eq:ineqs}
 3a<S,\qquad 2a+b<S,\qquad a+b+S/3<S,\qquad D>S/3,
\end{equation}
which hold because the first is equivalent to \(c<1\), the second to \(a<D\), and the third and the fourth to \(a+b<2D\), which follows from \(b<a<D\). In every row in which player \(i\) quits, \(i\) receives \(a\), \(b\) or \(S/3=a/c>a\), hence at least \(b\). The largest reward is \(D\).

\begin{proposition}\label{prop:counter}
Let \(c\in(0,1)\) and consider \(\Gamma_c\) from its live state.
\begin{enumerate}
\item[(i)] For every \(\delta\in(0,1)\) the \(\delta\)-discounted game has a stationary Nash equilibrium.
\item[(ii)] For every sequence \(\delta_k\to0\) and every choice of stationary \(\delta_k\)-discounted Nash equilibria \(x^k\), the discounted absorption factors \(d^k\) tend to \(c\) and the discounted payoffs tend to \((a,a,a)\).
\item[(iii)] Every terminal \(\epsilon\)-Nash profile has terminal payoffs summing to at least \(S(1-\epsilon/b)\). Hence \((a,a,a)\), whose sum is \(3a=cS<S\), is not a limit of payoffs of terminal \(\epsilon_k\)-Nash profiles with \(\epsilon_k\to0\), and by Corollary~\ref{cor:terminal} it is not a uniform equilibrium payoff.
\end{enumerate}
\end{proposition}

\begin{proof}
A stationary profile is a vector \(p=(p_1,p_2,p_3)\) of quitting probabilities. Let \(\pi(A)\) be the probability that the quitter set at a stage is \(A\), \(\pi_{-i}\) the law of the set of quitters other than \(i\), and \(h(p)=1-\prod_j(1-p_j)\) the per-stage absorption probability. Let \(Q_i(p_{-i})=\sum_B\pi_{-i}(B)r_i(B\cup\{i\})\) be \(i\)'s reward from quitting now.

\emph{Step 1: there is no stationary terminal equilibrium.} Suppose \(p\) were a stationary profile that is a terminal \(0\)-Nash profile, with terminal values \(V_i\). Two strategies of \(i\) are ``quit now'' and ``continue now, then follow \(p_i\)''; the first gives \(Q_i\) and the second \(C_i=\sum_{B\ne\emptyset}\pi_{-i}(B)r_i(B)+\pi_{-i}(\emptyset)V_i\). Equilibrium requires \(V_i\ge Q_i\) and \(V_i\ge C_i\), and the first-stage decomposition gives \(V_i=p_iQ_i+(1-p_i)C_i\); so \(p_i>0\) implies \(V_i=Q_i\).
\emph{All three players quit with positive probability.} Then play absorbs almost surely and \(\sum_iV_i=S\), so \(f(p):=\sum_iQ_i(p_{-i})=S\). The function \(f\) is affine in each \(p_j\), so it is the average of its values at the corners of \([0,1]^3\) under the product of Bernoulli laws with parameters \(p_j\). At the corner where the set \(K\) quits surely, \(f=\sum_ir_i(K\cup\{i\})\), which equals \(3a\) for \(K=\emptyset\); \(a+b+a=2a+b\) for \(K=\{j\}\) (players \(j\), \(j+1\), \(j+2\) receive \(a\), \(b\), \(a\)); \(a+b+S/3\) for \(K=\{j,j+1\}\); and \(S\) for \(K=\{1,2,3\}\). By \eqref{eq:ineqs} every corner other than the last has value strictly below \(S\), so \(f(p)=S\) forces \(p_1p_2p_3=1\). At \(p=(1,1,1)\), a player who continues receives \(D>S/3\) from the pair row of the other two, a contradiction.
\emph{Exactly two quit with positive probability}, say players \(1,2\) (the other pairs are rotations). Then \(Q_1=a\), because \(r_1(\{1\})=r_1(\{1,2\})=a\). Absorption gives player 1 the reward \(a\) from \(\{1\}\) or \(\{1,2\}\) and \(b<a\) from \(\{2\}\), which has positive probability unless \(p_1=1\); so \(V_1=a\) forces \(p_1=1\). Then player 2 receives \(b\) by quitting and \(D\) by continuing, so \(V_2=Q_2=b<D=C_2\), a contradiction.
\emph{Exactly one}, say \(j\): absorption is by \(\{j\}\), where player \(j+2\) receives \(b\), while quitting gives \(j+2\) the reward \(a\) from \(\{j+2\}\) or \(\{j+2,j\}\), a contradiction.
\emph{None}: the value is zero, while quitting gives \(a\).
This case analysis is in the spirit of Lemma~3.1 of \cite{ftv}; see also \cite[Theorem~12.8]{solanbook}.

\emph{Step 2: existence and vanishing quitting probabilities.} Stationary equilibria of discounted finite stochastic games exist by Fink \cite{fink} and Takahashi \cite{takahashi} (an absorbing state is a state with a single transition to itself, and the normalization multiplies all payoffs by \(\delta\), which does not change the equilibria); this is (i). For a stationary \(p\) with \(h(p)>0\) and hazard \(\delta\), the normalized discounted value is \(V^\delta_i(p)=\beta\sum_{A\ne\emptyset}\pi(A)r_i(A)/(\delta+\beta h(p))\) (absorption after \(T\) live stages pays \(\beta^Tr(A)\)), and it satisfies \(V^\delta_i=\beta\sum_{A\ne\emptyset}\pi(A)r_i(A)+\beta\pi(\emptyset)V^\delta_i=p_i\,\beta Q_i+(1-p_i)C^\delta_i\) with \(C^\delta_i=\beta[\sum_{B\ne\emptyset}\pi_{-i}(B)r_i(B)+\pi_{-i}(\emptyset)V^\delta_i]\). In a stationary discounted equilibrium, \(V^\delta_i\ge\beta Q_i\) and \(V^\delta_i\ge C^\delta_i\), and \(p_i>0\) implies \(V^\delta_i=\beta Q_i\). Suppose that along a subsequence \(p^k\to p^*\ne0\). Then \(h(p^*)>0\), \(V^{\delta_k}_i(p^k)\to V_i(p^*)=\sum_{A\ne\emptyset}\pi^*(A)r_i(A)/h(p^*)\), the terminal value of \(p^*\), and the two inequalities pass to the limit: \(V_i(p^*)\ge Q_i(p^*_{-i})\) and \(V_i(p^*)\ge C_i(p^*)\). These imply that \(p^*\) is a terminal equilibrium. Indeed, against \(p^*_{-i}\) and under any strategy of \(i\), the process equal to \(V_i(p^*)\) while play is live and to \(r_i(A)\) after absorption by \(A\) is a bounded supermartingale, by the two inequalities. On absorbing paths its limit is the terminal payoff; on paths that never absorb the terminal payoff is \(0<V_i(p^*)\), because all rewards are positive. By bounded convergence every strategy of \(i\) gets at most \(V_i(p^*)\). This contradicts Step 1, so \(p^k\to0\).

\emph{Step 3: the limits.} Let \(s_k=\sum_jp^k_j\to0\). Here \(s_k>0\), because the profile in which nobody quits has value zero while quitting gives \(\beta_ka>0\). The weight of a quitter set \(A\) in the discounted payoff is \(\omega_k(A)=\Ee[\beta_k^T;\text{absorption by }A]=\beta_k\pi_k(A)/(\delta_k+\beta_kh(p^k))\), and \(d^k=\sum_A\omega_k(A)\). Since \(\sum_{|A|\ge2}\pi_k(A)\le s_k^2/2\) and \(h(p^k)\ge s_k-s_k^2/2\), the joint weights satisfy \(\sum_{|A|\ge2}\omega_k(A)\le(s_k^2/2)/(s_k-s_k^2/2)\to0\). Along a subsequence let the solo weights \(\omega_k(\{j\})\) tend to \(z_j\ge0\), with \(\sum_jz_j\le1\). Then \(d^k\to\sum_jz_j\) and the payoffs tend to
\[
 \bar v_1=az_1+bz_2+Dz_3,\qquad \bar v_2=Dz_1+az_2+bz_3,\qquad \bar v_3=bz_1+Dz_2+az_3 .
\]
Since \(v^k_i\ge\beta_kQ_i(p^k_{-i})\) and \(Q_i(p_{-i})\to r_i(\{i\})=a\) as \(p\to0\), every \(\bar v_i\ge a\). If \(z_i>0\), then \(p^k_i>0\) for large \(k\), so \(v^k_i=\beta_kQ_i(p^k_{-i})\to a\) and \(\bar v_i=a\). If all \(z_j=0\), then \(\bar v=0<a\). If exactly one \(z_j>0\), player \(j+2\) gets \(bz_j<a\). If exactly \(z_1,z_2>0\), then \(\bar v_1=az_1+bz_2<a(z_1+z_2)\le a\), contradicting \(\bar v_1=a\); the pairs \(\{2,3\}\) and \(\{3,1\}\) give \(\bar v_2=az_2+bz_3<a\) and \(\bar v_3=az_3+bz_1<a\). Each case contradicts \(\bar v\ge a\). Hence all \(z_j>0\) and \(\bar v=(a,a,a)\). Summing the three payoffs, \(S\sum_jz_j=3a\), so \(\lim d^k=3a/S=c\). Every subsequence has a further subsequence with these limits, so the whole sequence converges. The exclusion of one and two positive weights follows the case analysis in the proof of \cite[Theorem~12.9]{solanbook}.

\emph{Step 4: long-run approximate equilibria.} Let \(\sigma\) be terminal \(\epsilon\)-Nash, and let player \(i\) follow \(\sigma_i\) for \(N\) stages and quit at stage \(N+1\) if play is still live. Play is unchanged through stage \(N\); on \(\{T>N\}\) the deviation gives \(i\) at least \(b\), while \(\sigma\) gives at most \(D\) on \(\{N<T<\infty\}\) and zero on \(\{T=\infty\}\). Hence \(bP_\sigma(T>N)-DP_\sigma(N<T<\infty)\le\epsilon\), and letting \(N\to\infty\) gives \(P_\sigma(T=\infty)\le\epsilon/b\). The terminal payoffs sum to \(SP_\sigma(T<\infty)\ge S(1-\epsilon/b)\). The remaining claims follow, the last from the inclusion of the uniform equilibrium payoffs in \(W(s)\) in Corollary~\ref{cor:terminal}.
\end{proof}

Proposition~\ref{prop:counter} rules out payoff transfer at intermediate levels; it does not assert nonexistence of uniform equilibria, which exist in three-player absorbing games \cite{solan1999}. It is consistent with the transfer results: \(c\in(0,1)\), so Theorem~\ref{thm:endpoints} does not apply, and the stationary branches have a critical timescale, so Proposition~\ref{prop:mixture} does not apply either. Indeed, \(d^k=\beta_kh_k/(\delta_k+\beta_kh_k)\to c\) gives \(h_k/\delta_k\to\lambda:=c/(1-c)\) with \(h_k=h(p^k)\to0\), so \(P(\delta_kT>y)=(1-h_k)^{\lfloor y/\delta_k\rfloor}\to e^{-\lambda y}\) for \(y>0\), and \(P(a'\le\delta_kT\le b')\to e^{-\lambda a'}-e^{-\lambda b'}>0\).

\section{Scope}\label{sec:scope}

The identification theorem needs the honest player's fresh action to be independent of the coalition's contemporaneous choice given the public history. The fixed order in which a stage's actions are processed gives nobody advance access to these draws. The theorem protects each honest player; it does not claim to identify every member of a coalition, which can be impossible \cite[Remark~2.5]{alonjournal}. The equilibrium results compare unilateral deviations; they do not concern coalitional equilibrium or sequential rationality in punishment subgames, and the punishments are not subgame perfect. They remove the need to observe mixing probabilities in the transfer regimes stated above. They do not settle existence. In particular, our results say nothing about discounted equilibria whose prescribed absorption occurs on the discount timescale, the case excluded from Theorem~\ref{thm:endpoints} and Proposition~\ref{prop:mixture}, and Proposition~\ref{prop:counter} shows that absorption mass alone cannot decide that case. With more than two players, existence of a uniform equilibrium payoff in finite stochastic games when only realized actions are observed is recorded as open in \cite[Sec.~1.1]{neyman}; Schiffner \cite{schiffnerlean,schiffnerpaper} proves that every finite stochastic game with public states and realized actions, with any number of players, has a uniform equilibrium payoff from every initial state.

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, Astra~6.2 (OpenAI) and Claude Fable~5.2 (Anthropic), inside his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the blame rule, the bounds, the transfer results and the first version of the text and programs were obtained mainly with Astra~6.2; Claude Fable~5.2 carried out separate checks of the proofs, the programs and the credits to earlier work, and made the corrections that came out of the checks (credits to earlier work, written-out proofs, corrected citations). The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, Claude Fable~5.2, which checked the arguments separately and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} Theorem~\ref{thm:coalition} in its three parts, Propositions~\ref{prop:lower}, \ref{prop:aggregate} and~\ref{prop:halving}, Corollary~\ref{cor:walks}, Lemmas~\ref{lem:punish}, \ref{lem:lower} and~\ref{lem:zero}, Theorem~\ref{thm:endpoints}, Proposition~\ref{prop:mixture}, Corollary~\ref{cor:terminal}, the example after it, Proposition~\ref{prop:counter} and the remark on its critical timescale are proved in the text; the proofs contain no computer-assisted step. Quoted and not proved here: Lemma~4.5 of Neyman's preprint \cite{neyman}, the abstract estimate behind Lemmas~\ref{lem:punish} and~\ref{lem:lower}, which that preprint attributes to Mertens and Neyman \cite{mertensneyman} and to Neyman \cite{neyman2003}; the preprint is recent (version~1 of 9 December 2026), and Lemmas~\ref{lem:punish}, \ref{lem:lower} and~\ref{lem:zero}, and through them Theorem~\ref{thm:endpoints}, Proposition~\ref{prop:mixture} and the inclusion of \(W(s)\) in the uniform equilibrium payoffs in Corollary~\ref{cor:terminal}, rest on it; the reverse inclusion in Corollary~\ref{cor:terminal}, and with it part~(iii) of Proposition~\ref{prop:counter}, uses only bounded convergence and does not rest on it; Lemma~4.1 of the same preprint, for the existence of the limit \(m_i\); the independence of the thresholds of Lemma~4.5 from the process is taken from its proof (choice of \(M\) through Lemma~4.3 and of \(N\) from the bounds), not from its statement; the existence of stationary discounted equilibria \cite{fink,takahashi}, used in Proposition~\ref{prop:counter}(i); the orders \(N^{-1/2}\) and \(1/\log N\) of the probability of no return of the simple random walk, used in Corollary~\ref{cor:walks}, as recalled in \cite[Sec.~5]{alonjournal}; and standard results of probability (optional stopping, convergence of nonnegative supermartingales, L\'evy's upward theorem, the Borel--Cantelli lemma, outer regularity of Borel probabilities). Section~4.5 of \cite{neyman} is written for observed mixed actions; the text uses only the abstract Lemma~4.5, with the filtration and the realized rewards given in the proof of Lemma~\ref{lem:punish}. Only computed, and not used in any proof: that the game of Proposition~\ref{prop:counter} has exactly one stationary discounted equilibrium, symmetric and interior, at the twenty pairs of \(c\) and \(\delta\) tested, for \(a=1\) and \(b=1/2\). No statement of the first version of the text was found to be false; version~1.1 makes the following corrections. The exact constants for Borel events were argued in a paragraph outside the proof of Theorem~\ref{thm:coalition}, whose proof gave only \(p+\xi\); the argument, with its null set and the Borel choice of labels, is now part (b) of the proof, and the statement now treats \(p=0\) separately. The treatment of unsupported actions is now the freezing of the whole stage. Two different equations carried the same number. Steps that were only outlined are now written out: the supermartingale property, the choice of the cutoff and of the thresholds in Theorem~\ref{thm:endpoints} and Proposition~\ref{prop:mixture}, the separation outside the set \(Z\), the final comparisons and the prescribed payoffs, the lower guarantee used in Corollary~\ref{cor:terminal}, the deviation ``follow the profile, then quit'' and the multiaffine argument in Proposition~\ref{prop:counter}, and the formula of the discounted payoff. The undefined word for the prescribed profile was removed. Credits to earlier work were added, as listed below; in particular the equality of Corollary~\ref{cor:terminal} and the example after it, which the first version presented as new, are now credited to \cite{cowgill}. The punishment estimate is now cited to the abstract Lemma~4.5 of \cite{neyman} and to \cite{neyman2003}, not to Section~4.5 of \cite{neyman}. The pointer for the lim-average criterion was corrected, and the last sentence of Section~\ref{sec:scope} now states the open problem with a source. The rule of Theorem~\ref{thm:coalition} was also recomputed on other finite trees by a separately written program, with exact worst cases over all coalition strategies; all bounds of Section~\ref{sec:attribution} that were tested held, and several were attained. The programs that came with the first version reproduced their recorded output exactly, apart from line endings. Of the work of Solan and Vieille only Remark~2.9 is used, and the section and result numbers given for Solan's book are those of its pre-publication text. The articles of Vrieze and Thuijsman, of Solan (1999), of Mertens and Neyman, the chapter of Neyman (2003), the articles of Fink and Takahashi and Ville's monograph are cited only for results that are standard knowledge, and we have not checked these against the original texts.

\textbf{Earlier work:} For one deviator, existence of blame functions with error of order \(\sqrt p\), the tightness example for two players, the halving of the suspect set and the Borel--Cantelli device for events of probability zero are due to Alon, Gunby, He, Shmaya and Solan \cite{alonjournal}; the question answered by Theorem~\ref{thm:coalition} for \(k=n-1\) is from the first version of their work \cite[Sec.~5]{alonpre}. The treatment of stochastic transitions as a move of nature in the single-deviator setting is in Flesch and Solan \cite[Remark~4.11]{fleschsolan}. The counter construction behind the uniform minmax punishment is due to Mertens and Neyman \cite{mertensneyman}; its use for the minmax of one player against several independent punishers is in Neyman \cite{neyman2003}, and its abstract form is \cite[Lemma~4.5]{neyman}. The finite-horizon counterpart of Theorem~\ref{thm:endpoints}(a), with the same construction, and the equality of Corollary~\ref{cor:terminal} with the example after it are in the public repository \cite{cowgill} (notes of 10 December 2026); the positive case with one live state is in \cite[Remark~2.9]{solanvieille}, and the same-profile result for a single nonabsorbing entry is \cite[Theorem~11.8]{solanbook}. The solo-quit rows of the game of Proposition~\ref{prop:counter} follow the cyclic pattern of the game of Flesch, Thuijsman and Vrieze \cite{ftv}, the case analyses in its proof follow Lemma~3.1 of \cite{ftv} and the proofs of Theorems~12.8 and~12.9 of Solan's book \cite{solanbook}, and Sorin's game \cite{sorin} already shows limits of discounted equilibrium payoffs that are not uniform equilibrium payoffs. For stationary profiles in absorbing games, the distinction according to the limit of the discounted absorption weight is classical \cite{vt,solan1999}. For finite quitting games, the Lean repository \cite{elazarg} contains a formal proof that existence of terminal approximate equilibria at every positive error is equivalent to existence of a uniform equilibrium payoff. What Theorem~\ref{thm:endpoints}(b), Proposition~\ref{prop:mixture} and Proposition~\ref{prop:counter} add is stated with each of them; they are proved here.

\textbf{Limits:} Theorem~\ref{thm:coalition} protects each honest player against every coalition, but it does not identify the coalition, and for randomized rules with \(k<n-1\) the gap between the constants \(1/n\) and \(1/(k+1)\) is not closed. The explicit random-walk rules cover only walks run for a fixed number of steps, in the model fixed in Section~\ref{sec:attribution}. The stochastic-game results concern finite games, unilateral deviations and punishments that are not subgame perfect; they cover the fast endpoint, and in recursive games the slow endpoint and mixtures without a critical timescale. They do not cover the critical timescale, where Proposition~\ref{prop:counter} shows that absorption mass alone cannot decide, and they do not settle the existence of uniform equilibrium payoffs. Proposition~\ref{prop:counter} concerns stationary discounted equilibria only, and the lim-average conclusion is proved only at the fast endpoint, from the initial state. The punishment estimate is quoted from a recent preprint. Corollary~\ref{cor:terminal} is not new. The programs check finite instances only, and the checks share the limits of AI-assisted checking; the results have not yet been peer reviewed.

{\sloppy\textbf{Programs and saved outputs:} The programs are written in Python~3 and are at \url{https://github.com/tatashbar/identifying-deviator-coalition}, in the folder \texttt{code}; each is run from that folder with \texttt{python3 -I -B}. \texttt{verify\_attribution.py} (about 20 seconds, standard library) computes the rule of Theorem~\ref{thm:coalition} in exact rational arithmetic on finite trees with binary actions and checks, by exact worst cases over all coalition strategies, both bounds for every coalition on three trees with three players and for coalitions of size \(n-1\) on the sharpness example with \(n=2,\ldots,8\), where both bounds are attained. \texttt{verify\_transfer.py} (under a second, standard library) checks the payoff table and the corner values used in Step~1 of the proof of Proposition~\ref{prop:counter} for five values of \(c\). \texttt{check\_rule\_trees.py} and \texttt{check\_rule\_larger\_trees.py} (about 15 and 10 seconds; they need \texttt{mpmath}) recompute the rule separately on several hundred random trees with up to four players, general finite alphabets, history-dependent laws and outcome draws, and check the bounds of Theorem~\ref{thm:coalition}, the worst case of its rule on the example of Proposition~\ref{prop:lower}, the bounds of Propositions~\ref{prop:aggregate} and~\ref{prop:halving}, the supermartingale bound \eqref{eq:supermart} (for a variant of the freezing convention with the same labels; see \texttt{code/README.md}) and the bound \(\sqrt p\) on short one-dimensional walks driven alternately by two players. \texttt{stationary\_equilibria.py} (about 30 seconds; it needs \texttt{sympy}) enumerates the stationary discounted equilibria of the game of Proposition~\ref{prop:counter} for \(a=1\), \(b=1/2\) and twenty pairs of \(c\) and \(\delta\). The file \texttt{code/README.md} gives the command of each program and what it does not check; the saved outputs are in \texttt{code/outputs}. The proofs establish the results; the programs check finite instances.\par}

\textbf{Changes from version 1.0:} The passage on existence at the end of Section~\ref{sec:scope} now says that the problem is recorded as open in \cite[Sec.~1.1]{neyman} and names the theorem of Schiffner \cite{schiffnerlean,schiffnerpaper}, by which every finite stochastic game with public states and realized actions has a uniform equilibrium payoff from every initial state. The paragraph on related work in the introduction now relates, for one deviator, the deterministic rule of Theorem~\ref{thm:coalition} and the bound of Proposition~\ref{prop:aggregate} to Lemma~3.5 of \cite{schiffnerpaper}. The reference list has two new entries. No theorem, proof, number or program was changed.

\end{document}